\pdfoutput=1
\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt]{article}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{textcomp}
\usepackage{lmodern}
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{longtable,booktabs,array}
\usepackage{caption}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,longtable}
\usepackage{tikz}
\usetikzlibrary{decorations.pathreplacing}
\tikzset{queen/.pic={
  \fill[black] (-0.30,-0.32) rectangle (0.30,-0.20);
  \fill[black] (-0.26,-0.20) -- (-0.34,0.16) -- (-0.15,-0.02) -- (-0.08,0.26) -- (0,0.00) -- (0.08,0.26)
     -- (0.15,-0.02) -- (0.34,0.16) -- (0.26,-0.20) -- cycle;
  \foreach \x/\y in {-0.34/0.16,-0.08/0.26,0.08/0.26,0.34/0.16} \fill[black] (\x,\y+0.05) circle (0.055);
}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\makeatletter
\@ifundefined{xmpquote}{}{}
\makeatother
\hypersetup{
  pdftitle={Eight nonattacking queens on an n \textbackslash times n board: the exact generating function and a minimal recurrence of order 477},
  colorlinks=true,
  linkcolor={blue},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={blue},
  pdfcreator={LaTeX via pandoc}}

\title{Eight nonattacking queens on an \(n \times n\) board: the exact
generating function and a minimal recurrence of order 477}
\author{Bill Parker\\[2pt]\small Mind37}
\date{December 8, 2026}

\begin{document}
\maketitle
\begin{abstract}
Let \(a_8(n)\) be the number of ways to place eight mutually
nonattacking queens on an \(n \times n\) chessboard. In 2014 Kot\v{e}\v{s}ovec
conjectured that \(a_8\) satisfies a linear recurrence of order 477,
with an explicit denominator (OEIS A252593). We compute the generating
function exactly, as a rational function in lowest terms:
\[\sum_{n \ge 0} a_8(n)\, x^n = \frac{P(x)}{D_8(x)}.\] The numerator
\(P\) has degree 476. The denominator has degree 477:
\[D_8 = (1-x)^{17}\,\Phi_2^{12}\,\Phi_3^{10}\,\Phi_4^{8}\,\Phi_5^{8}\,\Phi_6^{6}\,\Phi_7^{6}\,\Phi_8^{6}\;
\prod_{m=9}^{13} \Phi_m^{4} \; \prod_{m=14}^{21} \Phi_m^{2},\] where
\(\Phi_m\) is the \(m\)-th cyclotomic polynomial. Consequently the least
order of an eventual linear recurrence satisfied by \(a_8\) is 477,
confirming the conjecture. The numerator, which to our knowledge has not
been published before, determines every value \(a_8(n)\).

\medskip

The method differs from our earlier computation for seven queens.
Inclusion--exclusion over the intersection lattice of the 112 attack
hyperplanes is reorganised by the exponential formula so that only
\emph{connected} flats are needed, one representative per symmetry
class: 3,683,371 classes for eight queens. Their M\"{o}bius values are
obtained exactly from Weisner's theorem and class-level cover counts,
and their lattice-point counts from exact Ehrhart series of polytopes of
dimension at most 9. An a priori denominator bound of degree 2,380,
derived from the computed vertex denominators, reduces the certification
to finitely many exact coefficients. The result is computer-assisted. A
second implementation, written separately from a specification and using
different algorithms at every step, reproduces the identical numerator
and denominator; the counts \(a_8(18), \dots, a_8(21)\), computed by
direct enumeration, and the leading coefficients known from Chaiken,
Hanusa and Zaslavsky agree with the result. \medskip


(secondary).
\end{abstract}

\section{Introduction}\label{introduction}

The eight queens puzzle asks for a way to place eight queens on a
chessboard so that no two attack each other, that is, no two share a
row, a column or a diagonal. The chess composer Max Bezzel posed it in
1848. Franz Nauck published all 92 solutions in 1850 and asked the same
question for \(n\) queens on an \(n \times n\) board, and the problem
soon drew the attention of Gauss {[}4{]}. It has since become a standard
example in combinatorics and in computer science, where it is a classic
exercise in backtracking search. Even so, no formula is known that
computes the number of solutions for \(n\) queens efficiently: it is
known exactly only for \(n \le 29\) (OEIS A000170 {[}16{]}), and its
asymptotic rate of growth was determined only in 2021 {[}17{]}. Bell and
Stevens {[}4{]} survey the many variants that have been studied.

This paper is about one of those variants, in which the number of queens
is fixed and the board grows. For a fixed number \(q\) of queens, let
\(a_q(n)\) be the number of ways to place \(q\) queens on an
\(n \times n\) board so that no two share a row, a column or a diagonal.
The classical problem is the diagonal \(q = n\); for example,
\(a_8(8) = 92\). Figure \ref{fig:board} shows one placement on a larger
board. For two queens the count is a polynomial,
\(a_2(n) = n(n-1)(n-2)(3n-1)/6\), which can be found by hand; from three
queens on it also depends on the residue of \(n\) modulo a period that
grows with \(q\).

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.42]
\fill[gray!22] (1,11) rectangle +(1,1);
\fill[gray!22] (3,11) rectangle +(1,1);
\fill[gray!22] (5,11) rectangle +(1,1);
\fill[gray!22] (7,11) rectangle +(1,1);
\fill[gray!22] (9,11) rectangle +(1,1);
\fill[gray!22] (11,11) rectangle +(1,1);
\fill[gray!22] (0,10) rectangle +(1,1);
\fill[gray!22] (2,10) rectangle +(1,1);
\fill[gray!22] (4,10) rectangle +(1,1);
\fill[gray!22] (6,10) rectangle +(1,1);
\fill[gray!22] (8,10) rectangle +(1,1);
\fill[gray!22] (10,10) rectangle +(1,1);
\fill[gray!22] (1,9) rectangle +(1,1);
\fill[gray!22] (3,9) rectangle +(1,1);
\fill[gray!22] (5,9) rectangle +(1,1);
\fill[gray!22] (7,9) rectangle +(1,1);
\fill[gray!22] (9,9) rectangle +(1,1);
\fill[gray!22] (11,9) rectangle +(1,1);
\fill[gray!22] (0,8) rectangle +(1,1);
\fill[gray!22] (2,8) rectangle +(1,1);
\fill[gray!22] (4,8) rectangle +(1,1);
\fill[gray!22] (6,8) rectangle +(1,1);
\fill[gray!22] (8,8) rectangle +(1,1);
\fill[gray!22] (10,8) rectangle +(1,1);
\fill[gray!22] (1,7) rectangle +(1,1);
\fill[gray!22] (3,7) rectangle +(1,1);
\fill[gray!22] (5,7) rectangle +(1,1);
\fill[gray!22] (7,7) rectangle +(1,1);
\fill[gray!22] (9,7) rectangle +(1,1);
\fill[gray!22] (11,7) rectangle +(1,1);
\fill[gray!22] (0,6) rectangle +(1,1);
\fill[gray!22] (2,6) rectangle +(1,1);
\fill[gray!22] (4,6) rectangle +(1,1);
\fill[gray!22] (6,6) rectangle +(1,1);
\fill[gray!22] (8,6) rectangle +(1,1);
\fill[gray!22] (10,6) rectangle +(1,1);
\fill[gray!22] (1,5) rectangle +(1,1);
\fill[gray!22] (3,5) rectangle +(1,1);
\fill[gray!22] (5,5) rectangle +(1,1);
\fill[gray!22] (7,5) rectangle +(1,1);
\fill[gray!22] (9,5) rectangle +(1,1);
\fill[gray!22] (11,5) rectangle +(1,1);
\fill[gray!22] (0,4) rectangle +(1,1);
\fill[gray!22] (2,4) rectangle +(1,1);
\fill[gray!22] (4,4) rectangle +(1,1);
\fill[gray!22] (6,4) rectangle +(1,1);
\fill[gray!22] (8,4) rectangle +(1,1);
\fill[gray!22] (10,4) rectangle +(1,1);
\fill[gray!22] (1,3) rectangle +(1,1);
\fill[gray!22] (3,3) rectangle +(1,1);
\fill[gray!22] (5,3) rectangle +(1,1);
\fill[gray!22] (7,3) rectangle +(1,1);
\fill[gray!22] (9,3) rectangle +(1,1);
\fill[gray!22] (11,3) rectangle +(1,1);
\fill[gray!22] (0,2) rectangle +(1,1);
\fill[gray!22] (2,2) rectangle +(1,1);
\fill[gray!22] (4,2) rectangle +(1,1);
\fill[gray!22] (6,2) rectangle +(1,1);
\fill[gray!22] (8,2) rectangle +(1,1);
\fill[gray!22] (10,2) rectangle +(1,1);
\fill[gray!22] (1,1) rectangle +(1,1);
\fill[gray!22] (3,1) rectangle +(1,1);
\fill[gray!22] (5,1) rectangle +(1,1);
\fill[gray!22] (7,1) rectangle +(1,1);
\fill[gray!22] (9,1) rectangle +(1,1);
\fill[gray!22] (11,1) rectangle +(1,1);
\fill[gray!22] (0,0) rectangle +(1,1);
\fill[gray!22] (2,0) rectangle +(1,1);
\fill[gray!22] (4,0) rectangle +(1,1);
\fill[gray!22] (6,0) rectangle +(1,1);
\fill[gray!22] (8,0) rectangle +(1,1);
\fill[gray!22] (10,0) rectangle +(1,1);
\fill[red!16] (2,11) rectangle +(1,1);
\fill[red!34] (7,11) rectangle +(1,1);
\fill[red!16] (3,10) rectangle +(1,1);
\fill[red!16] (7,10) rectangle +(1,1);
\fill[red!16] (11,10) rectangle +(1,1);
\fill[red!16] (4,9) rectangle +(1,1);
\fill[red!34] (7,9) rectangle +(1,1);
\fill[red!16] (10,9) rectangle +(1,1);
\fill[red!16] (5,8) rectangle +(1,1);
\fill[red!16] (7,8) rectangle +(1,1);
\fill[red!16] (9,8) rectangle +(1,1);
\fill[red!16] (6,7) rectangle +(1,1);
\fill[red!34] (7,7) rectangle +(1,1);
\fill[red!16] (8,7) rectangle +(1,1);
\fill[red!34] (0,6) rectangle +(1,1);
\fill[red!16] (1,6) rectangle +(1,1);
\fill[red!34] (2,6) rectangle +(1,1);
\fill[red!16] (3,6) rectangle +(1,1);
\fill[red!34] (4,6) rectangle +(1,1);
\fill[red!16] (5,6) rectangle +(1,1);
\fill[red!34] (6,6) rectangle +(1,1);
\fill[red!34] (8,6) rectangle +(1,1);
\fill[red!16] (9,6) rectangle +(1,1);
\fill[red!34] (10,6) rectangle +(1,1);
\fill[red!16] (11,6) rectangle +(1,1);
\fill[red!16] (6,5) rectangle +(1,1);
\fill[red!34] (7,5) rectangle +(1,1);
\fill[red!16] (8,5) rectangle +(1,1);
\fill[red!16] (5,4) rectangle +(1,1);
\fill[red!16] (7,4) rectangle +(1,1);
\fill[red!16] (9,4) rectangle +(1,1);
\fill[red!16] (4,3) rectangle +(1,1);
\fill[red!34] (7,3) rectangle +(1,1);
\fill[red!16] (10,3) rectangle +(1,1);
\fill[red!16] (3,2) rectangle +(1,1);
\fill[red!16] (7,2) rectangle +(1,1);
\fill[red!16] (11,2) rectangle +(1,1);
\fill[red!16] (2,1) rectangle +(1,1);
\fill[red!34] (7,1) rectangle +(1,1);
\fill[red!16] (1,0) rectangle +(1,1);
\fill[red!16] (7,0) rectangle +(1,1);
\draw[gray!70] (0,0) rectangle (12,12);
\pic[scale=0.42] at (3.5,11.5) {queen};
\pic[scale=0.42] at (5.5,10.5) {queen};
\pic[scale=0.42] at (11.5,8.5) {queen};
\pic[scale=0.42] at (7.5,6.5) {queen};
\pic[scale=0.42] at (0.5,4.5) {queen};
\pic[scale=0.42] at (9.5,3.5) {queen};
\pic[scale=0.42] at (10.5,1.5) {queen};
\pic[scale=0.42] at (2.5,0.5) {queen};
\end{tikzpicture}
\caption{Eight nonattacking queens on a $12 \times 12$ board, one of the $a_8(12) = 207{,}667{,}564$ placements.
The shaded squares are those attacked by the queen at their crossing: its row, its column and its two diagonals.
No other queen stands on them. This paper gives $a_8(n)$ for every $n$.}
\label{fig:board}
\end{figure}

Chaiken, Hanusa and Zaslavsky {[}6{]} showed, using the inside-out
polytopes of Beck and Zaslavsky {[}3{]}, that for each \(q\) the
function \(a_q(n)\) is a quasipolynomial in \(n\) of degree \(2q\).
Hence \(\sum_n a_q(n) x^n\) is a rational function whose denominator is
a product of cyclotomic polynomials, and \(a_q\) satisfies a linear
recurrence with constant coefficients. The least order of such a
recurrence is the degree of the reduced denominator (Lemma
\ref{lem:order}).

Kot\v{e}\v{s}ovec {[}12{]} computed many terms of these sequences and
conjectured their denominators. With Fibonacci numbers
\(F_1 = F_2 = 1\), \(F_3 = 2, \dots, F_8 = 21\), his pattern for \(q\)
queens is
\[D_q(x) = (1-x)^{2q+1} \prod_{k=3}^{q} \prod_{m = F_{k-1}+1}^{F_k} \Phi_m(x)^{2(q-k+1)},\]
with these degrees (OEIS A178717 {[}16{]}):

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}lrrrrrrrr@{}}
\toprule\noalign{}
\(q\) & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\deg D_q\) & 3 & 5 & 9 & 17 & 37 & 81 & 197 & 477 \\
\end{longtable}
}

For \(q \le 6\) the generating functions are in the OEIS, and the case
\(q = 7\) (order 197) was settled in {[}15{]}. For \(q = 8\) the OEIS
entry A252593 records order 477 as conjectured, with the 17 terms
\(a_8(1), \dots, a_8(17)\) and the asymptotic formula
\[a_8(n) = \frac{n^{16}}{40320} - \frac{n^{15}}{432} + \frac{221\, n^{14}}{2160} + O(n^{13}).\]

\begin{theorem}\label{thm:main}
For every $n \ge 0$, $a_8(n)$ is the coefficient of $x^n$ in $P(x)/D_8(x)$, where
$$D_8 = (1-x)^{17}\,\Phi_2^{12}\,\Phi_3^{10}\,\Phi_4^{8}\,\Phi_5^{8}\,\Phi_6^{6}\,\Phi_7^{6}\,\Phi_8^{6}\;
\prod_{m=9}^{13} \Phi_m^{4} \; \prod_{m=14}^{21} \Phi_m^{2}$$
has degree 477 and $P = \sum_{k=8}^{476} p_k x^k$ is the polynomial listed in Appendix B. $P$ and $D_8$ are coprime.
Hence the least order of an eventual linear recurrence satisfied by $a_8$ is 477, and $D_8$ is Kot\v{e}\v{s}ovec's
conjectured denominator.
\end{theorem}

\begin{corollary}\label{cor:period}
For all $n \ge 0$, $a_8(n)$ is a quasipolynomial in $n$ of degree 16 whose minimal period is
\[
\operatorname{lcm}(1, 2, \dots, 21) = 232{,}792{,}560.
\]
\end{corollary}

\begin{proof}
Since $\deg P < \deg D_8$, partial fractions give $a_8(n) = \sum_\zeta p_\zeta(n)\,\zeta^n$ for all $n \ge 0$,
the sum running over the roots $\zeta$ of $D_8$, with nonzero polynomials $p_\zeta$ because $P/D_8$ is in lowest
terms; $p_1$ has degree $17 - 1 = 16$. The functions $n^j \zeta^n$ are linearly independent, so a period $T$ must
satisfy $\zeta^T = 1$ for every root $\zeta$, and the least such $T$ is the least common multiple of the orders
$m = 1, \dots, 21$ of the roots.
\end{proof}

The theorem is computer-assisted. Sections 3--8 give the argument: each
step is a lemma with a proof, and the computation carries out the steps
whose inputs are too large for hand calculation. Section 9 describes the
computation and its checks, including a second implementation that
shares no code and almost no design choices with the first and
reproduces the identical \(P\) and \(D_8\).

\textbf{The method.} The seven-queen computation {[}15{]} sorted the
queens by row and worked with gap vectors; at eight queens its cost
projected to months. Here we return to the original inclusion--exclusion
over the flats of the attack arrangement in \(\mathbb{R}^{16}\). There
are \(5.3 \cdot 10^{11}\) flats, and we make the problem small in three
ways:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The exponential formula over connected components (Section 4) reduces
  it to flats in which all eight queens are tied together, the only
  genuinely new eight-queen contribution.
\item
  Symmetry (Section 5) reduces these to 3,683,371 classes.
\item
  M\"{o}bius values are computed from class-level cover counts by Weisner's
  theorem (Section 6), without ever enumerating an interval.
\end{enumerate}

Each class then contributes an exact Ehrhart series of a polytope of
dimension at most 9 (Section 7). The vertex denominators observed in
these polytopes give a denominator bound of degree 2,380 (Section 8),
against about 14,400 for the method of {[}15{]} at this size.

As in {[}15{]}, the numerator is the new object: an order-477 recurrence
needs 477 initial values, and only 17 are listed in the OEIS. The
rational function \(P/D_8\) gives every \(a_8(n)\), for example the
60-digit value \(a_8(10^4)\), in a fraction of a second.

\section{Least recurrence order and reduced
denominators}\label{least-recurrence-order-and-reduced-denominators}

Say that a sequence \(a\) satisfies an \emph{eventual recurrence of
order \(e\)} if there are rational \(c_1, \dots, c_e\) and a threshold
\(N\) such that \(a(n) = c_1 a(n-1) + \cdots + c_e a(n-e)\) for all
\(n \ge N\).

\begin{lemma}[{[15, Lemma 1]}]\label{lem:order}
Let $A(x) = \sum_{n \ge 0} a(n) x^n = P(x)/D(x)$ with $P, D \in \mathbb{Q}[x]$, $\gcd(P, D) = 1$ and $D(0) = 1$.
Then the least order of an eventual recurrence satisfied by $a$ is $\deg D$, and the recurrence of that order
with characteristic polynomial $x^{\deg D} D(1/x)$ holds for all $n > \deg P$.
\end{lemma}

\begin{proof}
Write $D(x) = 1 - d_1 x - \cdots - d_k x^k$ with $k = \deg D$. The coefficient of $x^n$ in $D \cdot A = P$ is
$a(n) - \sum_i d_i a(n-i)$, which vanishes for $n > \deg P$; so order $k$ is attained. Conversely, a recurrence of
order $e$ valid from $N$ on gives $E(x) = 1 - \sum_{i \le e} c_i x^i$ with $E \cdot A = Q$ a polynomial. Then
$E P = Q D$, and since $\gcd(P, D) = 1$, $D$ divides $E$. Hence $k \le \deg E \le e$.
\end{proof}

Since \(\deg P = 476 < 477\) in Theorem \ref{thm:main}, the order-477
recurrence holds for all \(n \ge 477\).

\section{Inclusion--exclusion over
flats}\label{inclusionexclusion-over-flats}

Label the queens \(1, \dots, q\) and give queen \(i\) the position
\((x_i, y_i)\). In \(\mathbb{R}^{2q}\), each pair \(i < j\) gives four
hyperplanes
\[x_i = x_j, \qquad y_i = y_j, \qquad x_i - y_i = x_j - y_j, \qquad x_i + y_i = x_j + y_j,\]
the \emph{attack hyperplanes}: \(4\binom{q}{2}\) in all (112 for
\(q = 8\)), all through the origin. Two queens on the same square lie on
the first two. A \emph{flat} is a nonempty intersection of attack
hyperplanes, the whole space being the empty intersection. Ordered by
reverse inclusion, the flats form a geometric lattice \(\mathcal{L}_q\)
with least element \(\hat 0 = \mathbb{R}^{2q}\); we write
\(\mu(F) = \mu_{\mathcal{L}_q}(\hat 0, F)\) for its M\"{o}bius function. For
a flat \(F\) and \(n \ge 0\) let
\[L_F(n) = \#\bigl(F \cap \{1, \dots, n\}^{2q}\bigr),\] the number of
board points satisfying the equations of \(F\), whether or not they
satisfy more.

\begin{lemma}[{Beck and Zaslavsky [3]; Chaiken, Hanusa and Zaslavsky [6]}]\label{lem:ie}
The number of ordered placements of $q$ mutually nonattacking queens on the $n \times n$ board is
$$N_q(n) = q!\,a_q(n) = \sum_{F \in \mathcal{L}_q} \mu(F)\, L_F(n).$$
\end{lemma}

This is the inside-out polytope formula specialised to the board; we
include the short proof for completeness.

\begin{proof}
A point $v \in \{1,\dots,n\}^{2q}$ is a nonattacking ordered placement exactly when it lies on no attack hyperplane.
Let $F(v)$ be the intersection of all attack hyperplanes containing $v$, a flat, and $f(G) = \#\{v : F(v) = G\}$. A
board point lies in $G$ exactly when $F(v) \subseteq G$, i.e. $F(v) \ge G$ in $\mathcal{L}_q$, so
$L_G(n) = \sum_{H \ge G} f(H)$. M\"{o}bius inversion from above gives $f(\hat 0) = \sum_{H} \mu(\hat 0, H) L_H(n)$, and
$f(\hat 0)$ counts the points on no hyperplane. Each set of $q$ squares in a nonattacking placement is counted $q!$
times.
\end{proof}

\textbf{The four partitions.} Each of the four linear forms \(x\),
\(y\), \(d = x - y\), \(a = x + y\) gives, for a flat \(F\), a partition
of the queens: \(i\) and \(j\) share a block when \(F\) lies in the
corresponding hyperplane of the pair. Since \(F\) is the intersection of
the hyperplanes containing it, the four partitions determine \(F\). Not
every 4-tuple of partitions arises: for example \(x_i = x_j\) and
\(y_i = y_j\) force \(d_i = d_j\) and \(a_i = a_j\). Every flat contains
the vectors \(\mathbf{1}_x\) and \(\mathbf{1}_y\) that translate all
queens by one column or one row, because every attack equation is a
difference of the same form at two queens.

\section{Connected flats and the exponential
formula}\label{connected-flats-and-the-exponential-formula}

For a flat \(F\), call queens \(i\) and \(j\) \emph{linked} if some
attack hyperplane of the pair \((i,j)\) contains \(F\). The blocks of
the connected components of this graph are the \emph{components} of
\(F\), and \(F\) is \emph{connected} if there is one component. For a
set \(B\) of queens and a flat \(G\) of the arrangement on \(B\) (in the
coordinates of \(B\)), write \(\mathcal{L}_B\) for that lattice.

\begin{lemma}\label{lem:product}
Let $F$ have components $B_1, \dots, B_s$. Then $F = F_{B_1} \times \cdots \times F_{B_s}$, where $F_{B}$ is the
intersection of the hyperplanes containing $F$ whose pair lies in $B$, taken in the coordinates of $B$. Moreover:

(a) $L_F(n) = \prod_r L_{F_{B_r}}(n)$;

(b) the interval $[\hat 0, F]$ of $\mathcal{L}_q$ is isomorphic to $\prod_r [\hat 0, F_{B_r}]$, so
$\mu(F) = \prod_r \mu(F_{B_r})$;

(c) each $F_{B_r}$ is a connected flat on $B_r$.
\end{lemma}

\begin{proof}
Every hyperplane containing $F$ has its pair inside one component, so the set $M_F$ of hyperplanes containing $F$
is the disjoint union of the sets $M_r$ of those with pairs in $B_r$, and hyperplanes of $M_r$ involve only the
coordinates of $B_r$. Hence $F = \bigcap M_F = \prod_r \bigcap M_r$. (a) The box is a product over the queens. (b)
The interval $[\hat 0, F]$ is the lattice of flats of the arrangement $M_F$, which is the direct sum of the
arrangements $M_r$ on disjoint coordinate sets; the flats of a direct sum are the products of flats of the summands,
ordered componentwise. The M\"{o}bius function of a product of posets is the product of the M\"{o}bius functions. (c) The
hyperplanes of $\mathcal{L}_{B_r}$ containing $F_{B_r}$ are exactly $M_r$, whose link graph on $B_r$ is
connected by the definition of components.
\end{proof}

\begin{lemma}\label{lem:converse}
Conversely, if $\{B_1, \dots, B_s\}$ is a set partition of the queens and $G_r$ is a connected flat on $B_r$ for each
$r$, then $G = G_1 \times \cdots \times G_s$ is a flat of $\mathcal{L}_q$ whose components are exactly
$B_1, \dots, B_s$, with $G_{B_r} = G_r$.
\end{lemma}

\begin{proof}
$G$ is the intersection of the hyperplanes defining the $G_r$, so it is a flat. Within $B_r$ the queens are linked
in $G$ as in $G_r$. A hyperplane of a pair $i \in B_r$, $j \in B_t$ with $r \ne t$ does not contain $G$: the
translations of the queens of $B_r$ alone by $\mathbf{1}_x$ and by $\mathbf{1}_y$ lie in $G$ (every flat on $B_r$
contains them). The first changes $x_i$, $d_i$ and $a_i$ by 1 and the second changes $y_i$ by 1, while neither moves
queen $j$; so none of the four hyperplanes of the pair contains $G$, and no two blocks are linked.
\end{proof}

For \(k \ge 1\) define the \emph{connected contribution}
\[C_k(n) = \sum_{F \text{ connected flat on } \{1,\dots,k\}} \mu(F)\, L_F(n).\]
By relabelling, the same sum over connected flats on any \(k\)-element
set of queens equals \(C_k(n)\). For one queen the only flat is
\(\mathbb{R}^2\), so \(C_1(n) = n^2\).

\begin{proposition}\label{prop:exp}
For every $n$, with $N_0 = 1$,
$$\sum_{q \ge 0} N_q(n) \frac{t^q}{q!} = \exp\Bigl(\sum_{k \ge 1} C_k(n) \frac{t^k}{k!}\Bigr).$$
Equivalently, for $q \ge 1$,
$$N_q(n) = \sum_{j=1}^{q} \binom{q-1}{j-1} C_j(n)\, N_{q-j}(n).$$
\end{proposition}

\begin{proof}
By Lemmas \ref{lem:product} and \ref{lem:converse}, $F \mapsto (\{B_r\}, (F_{B_r}))$ is a bijection from
$\mathcal{L}_q$ to pairs consisting of a set partition of $\{1,\dots,q\}$ and a connected flat on each block, and
$\mu(F) L_F(n)$ is the product of the blocks' values. Summing over flats in Lemma \ref{lem:ie} gives, over set
partitions $\pi$ of the queens,
$$N_q(n) = \sum_{\pi} \prod_{B \in \pi} C_{|B|}(n),$$
which is the exponential formula
[18, Cor. 5.1.6]. The recursion follows by singling out the block containing queen 1.
\end{proof}

So \(C_1, \dots, C_7\) determine \(N_1, \dots, N_7\), and \(N_8\) needs
only one new quantity, \(C_8\). A connected flat on \(k\) queens lies in
at least \(k-1\) independent hyperplanes (a spanning tree of pair
equations involves every queen, and the equations of a tree are
independent), so it has dimension at most \(2k - (k-1) = k+1\): at most
9 for \(k = 8\).

\section{Symmetry and classes}\label{symmetry-and-classes}

Let \(S_q\) permute the queen labels and let the dihedral group \(D_4\)
of the square act on every queen's position by the affine maps
\(p \mapsto Ap + b\) of \(\{1,\dots,n\}^2\) onto itself (\(A\) a signed
permutation matrix, \(b \in \{0,
n+1\}^2\)).

\begin{lemma}\label{lem:group}
The group $S_q \times D_4$ permutes the attack hyperplanes and acts on $\mathcal{L}_q$ by lattice automorphisms
that preserve $\mu$ and every $L_F(n)$. The half-turn acts trivially on flats, and the action on flats factors
through $S_q \times V$, where $V = \{\mathrm{id}, (x\,y), (d\,a), (x\,y)(d\,a)\}$ acts on the four forms; this group
has order $4 \cdot q!$.
\end{lemma}

\begin{proof}
An equation $\ell(p_i) = \ell(p_j)$ for a form $\ell$ becomes $\ell(A^{-1}(p_i - b)) = \ell(A^{-1}(p_j - b))$; the
translation cancels, and $\ell \circ A^{-1}$ is $\pm$ one of the four forms. The transpose swaps $x$ and $y$, fixes
$a$ and negates $d$; the reflection $x \mapsto n+1-x$ negates $x$, fixes $y$ and sends $d \mapsto -a$, $a \mapsto -d$.
So $D_4$ permutes the hyperplanes, acting on the forms through a homomorphism onto $V$, whose kernel contains the
half-turn (which negates every form). Since a flat is determined by its four partitions and the group maps the
partition of form $\ell$ to the partition of its image form, the kernel fixes every flat. The induced maps on flats
are linear and preserve inclusion, hence $\mu$. Finally $p \mapsto Ap + b$ maps the board points of $F$ bijectively to
those of its image, because $b$ is a combination of $\mathbf{1}_x, \mathbf{1}_y \in F$.
\end{proof}

Hence, summing over the classes \([F]\) of connected flats on \(k\)
queens, with \(|[F]|\) the number of flats in the class,
\[C_k(n) = \sum_{[F]} |[F]|\,\mu(F)\,L_F(n).\]

\textbf{Generating the classes.} In a geometric lattice every element of
rank \(r \ge 1\) covers an element of rank \(r-1\), and the upper covers
of a flat \(x\) are the flats \(x \cap h\) for the hyperplanes
\(h \not\supseteq x\). So all classes are reached rank by rank from
\(\hat 0\) by taking upper covers of one representative per class. Each
flat is stored by its four partitions, its closure (the set of all
hyperplanes containing it) is computed exactly, and it is put into
canonical form: the least encoding of the four partitions over the group
of Lemma \ref{lem:group}, after a colour refinement of the queens by
invariants limits which relabellings must be tried. The same search
gives the stabiliser order and hence \(|[F]|\). The numbers of classes
are:

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}rrrr@{}}
\toprule\noalign{}
\(k\) & classes & connected classes & flats (labelled) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
4 & 85 & 63 & 3,027 \\
5 & 632 & 509 & 178,276 \\
6 & 8,274 & 7,283 & 17,202,935 \\
7 & 154,011 & 142,308 & 2,522,481,093 \\
8 & 3,886,592 & 3,683,371 & 531,693,817,124 \\
\end{longtable}
}

The connected eight-queen classes have dimensions 2 (one class: all
queens on one square) to 9, with 8,608 classes of the largest dimension.

\section{M\"{o}bius values from class
counts}\label{muxf6bius-values-from-class-counts}

The M\"{o}bius values must count actual flats: a class is not a flat, and
treating it as one gives wrong values. We use only covers.

\begin{lemma}[Weisner, averaged]\label{lem:weisner}
For a flat $F \ne \hat 0$ let $M_F$ be the set of hyperplanes containing $F$. Then
$$\mu(F) = -\frac{1}{|M_F|} \sum_{x \lessdot F} \mu(x)\,\bigl(|M_F| - |M_x|\bigr),$$
the sum over the lower covers $x$ of $F$.
\end{lemma}

\begin{proof}
Weisner's theorem [18, Cor. 3.9.3] states that for an atom $h \le F$ of a finite lattice,
$\sum_{x : x \vee h = F} \mu(\hat 0, x) = 0$. In a geometric lattice, if $h \not\le x$ and $x \vee h = F$ then $x \lessdot F$
(semimodularity), and conversely every lower cover $x$ of $F$ with $h \not\le x$ has $x \vee h = F$; the only other
term is $x = F$. Hence $\mu(F) = -\sum_{x \lessdot F,\ h \not\le x} \mu(x)$. Average over the $|M_F|$ atoms $h \le F$:
a lower cover $x$ is counted for the $|M_F| - |M_x|$ atoms not below it.
\end{proof}

\begin{lemma}[cover counts by class]\label{lem:covers}
For classes $[x]$ and $[F]$, the number $c([x], F)$ of lower covers of $F$ in $[x]$ is the same for every $F$ in its
class, and
$$c([x], F)\,|[F]| = |[x]|\,u(x, [F]),$$
where $u(x, [F])$ is the number of upper covers of $x$ that lie in $[F]$.
\end{lemma}

\begin{proof}
Both sides count the pairs $(x', F')$ with $x' \in [x]$, $F' \in [F]$ and $x' \lessdot F'$, grouped by $F'$ and by
$x'$; group elements preserve covering, so both counts are constant on classes.
\end{proof}

A connected flat may have disconnected lower covers, but not very
disconnected ones. If \(x \lessdot F\), then \(F = x \vee h\) for any
hyperplane \(h \le F\) with \(h \not\le x\). The hyperplane \(h\) is a
single pair equation, so it joins at most two components of \(x\); hence
if \(F\) is connected, \(x\) has at most two components. The \(\mu\) of
a disconnected flat is the product of its components' values (Lemma
\ref{lem:product}), taken from the tables for fewer queens. So every
class's \(\mu\) follows from upper covers only (at most 112 per
representative), processed by increasing rank.

Checks:

\begin{itemize}
\tightlist
\item
  At \(k = 8\), every \(c([x], F)\) and every \(\mu\) came out an
  integer.
\item
  \(\mu\) is multiplicative over the components of every disconnected
  class.
\item
  \(\sum \mu(F)\) over all \(5.3 \cdot 10^{11}\) labelled flats (via
  orbit sizes) is \(0\), as it must be in a lattice with more than one
  element.
\item
  For \(k \le 4\), every labelled flat's \(\mu\), from the defining
  recursion on the brute-force lattice, equals its class value, and the
  orbit sizes sum to the number of labelled flats.
\end{itemize}

\section{The lattice-point series of a
flat}\label{the-lattice-point-series-of-a-flat}

\textbf{Block coordinates.} Fix a flat \(F\) on \(k\) queens. Use one
coordinate per block of its \(x\)-partition and one per block of its
\(y\)-partition, \(N \le 2k\) coordinates \(z\) in all. The map
\(\varphi\) sending a point of \(F\) to these values is injective (it
forgets only copies) and maps \(F\) onto the solution space
\(\widetilde F = \{z : Az = 0\}\) of the integer equations given by the
\(d\)- and \(a\)-partitions. It maps integer points to integer points
and the box \(\{1,\dots,n\}^{2k}\) to \(\{1,\dots,n\}^N\), in both
directions. If two queens share a square, their coordinates coincide in
every form and they occupy the same two blocks, so deleting one of them
gives the same \(\widetilde F\); flats with identical \(\widetilde F\)
(after canonical relabelling) are counted once with their weights added.
This leaves 2,945,135 distinct counting problems for the 3,683,371
connected eight-queen classes.

\begin{lemma}\label{lem:kernel}
Let $A \in \mathbb{Z}^{m \times N}$ and let $U \in GL_N(\mathbb{Z})$ be such that $AU = [H \mid 0]$ with $H$ of full
column rank. Then the last $N - \operatorname{rank} A$ columns of $U$ form a basis $K$ of the lattice
$\Lambda = \ker A \cap \mathbb{Z}^N$.
\end{lemma}

\begin{proof}
The columns lie in $\Lambda$. For $z \in \Lambda$ put $w = U^{-1}z \in \mathbb{Z}^N$; then $0 = Az = H w'$ with $w'$ the
first $\operatorname{rank} A$ entries of $w$, so $w' = 0$ and $z$ is an integer combination of the last columns.
\end{proof}

\(U\) is obtained by unimodular column operations (column echelon form).
This basis spans all integer points of \(\widetilde F\); a basis read
off a rational parametrisation can span a sublattice and give wrong
counts.

\textbf{The polytope and its Ehrhart series.} \(\widetilde F\) contains
the all-ones vector of the block coordinates
(\(\varphi(\mathbf{1}_x + \mathbf{1}_y)\)), so subtracting it maps the
board points \(\{1,\dots,n\}^N\) to \(\{0, \dots, n-1\}^N\) within the
same lattice. With \(d = \dim F\), let
\[Q = \{\lambda \in \mathbb{R}^d : 0 \le K\lambda \le \mathbf{1}\}, \qquad
E_F(z) = \sum_{t \ge 0} \#(tQ \cap \mathbb{Z}^d)\, z^t,\] the polytope
and its Ehrhart series. Then \(L_F(0) = 0\) and
\(L_F(n) = [z^{n-1}]\,E_F(z)\) for \(n \ge 1\), so
\[\sum_{n \ge 0} L_F(n)\, z^n = z\,E_F(z).\] \(Q\) is a full-dimensional
rational polytope: \(K\lambda_0 = \tfrac12\mathbf{1}\) for some
\(\lambda_0\), which is interior.

\textbf{Vertices.} \(E_F(z) = \sum z^t\) over the integer points
\((\lambda, t)\) of the cone
\[C = \{(\lambda, t) \in \mathbb{R}^{d+1} : 0 \le K\lambda \le t\mathbf{1}\}.\]
\(C\) is pointed and full-dimensional because \(Q\) is bounded and
full-dimensional, and its extreme rays, computed exactly by the
double-description method {[}13{]}, are \((t v, t)\) for the vertices
\(v\) of \(Q\); for a primitive integer ray, \(t\) is the
\emph{denominator} of the vertex \(v\) in the lattice. The largest
vertex denominator over all eight-queen polytopes is \(21 = F_8\).

\textbf{Triangulation.} \(C\) is triangulated into simplicial cones
spanned by extreme rays by a pulling triangulation {[}9, Sect. 4.3{]}:
for a face \(G\) with least-numbered ray \(v\), if \(G\) is simplicial
it is its own triangulation; otherwise join \(v\) to the triangulations
of the facets of \(G\) not containing \(v\). Facets are found
combinatorially (the ray sets tight on one more inequality whose rank
drops by exactly one), and each face is triangulated once and memoised,
so shared faces receive the same triangulation and the pieces meet
properly.

\begin{lemma}[half-open decomposition, after K\"{o}ppe and Verdoolaege {[11]}]\label{lem:halfopen}
Let $C = \bigcup_\sigma \sigma$ be a triangulation into full-dimensional simplicial cones, and let $y \in
\operatorname{int} C$ satisfy $\langle \nu, y \rangle \ne 0$ for every inner facet normal $\nu$ of every $\sigma$. Let
$\tilde\sigma$ be $\sigma$ with every facet $i$ with $\langle \nu_i, y \rangle < 0$ removed. Then $C$ is the
disjoint union of the $\tilde\sigma$.
\end{lemma}

\begin{proof}
Let $x \in C$. For small $\varepsilon > 0$, $x + \varepsilon y \in \operatorname{int} C$ and
$\langle \nu, x + \varepsilon y \rangle \ne 0$ for every facet normal $\nu$ of every $\sigma$; such a point lies in the
interior of exactly one $\sigma$, the same for all small $\varepsilon$. Now $x + \varepsilon y \in \operatorname{int}\sigma$
for all small $\varepsilon$ iff for every facet $i$ of $\sigma$ either $\langle \nu_i, x\rangle > 0$, or
$\langle \nu_i, x \rangle = 0$ and $\langle \nu_i, y \rangle > 0$; this is exactly $x \in \tilde\sigma$.
\end{proof}

The program takes \(y\) to be the sum of the rays (an interior point)
perturbed lexicographically: \(\langle \nu, y \rangle\) is read as the
sign of the first nonzero entry of
\((\langle \nu, y_0\rangle, \nu_1, \nu_2, \dots)\), which is never zero.
A real \(y = y_0 + \delta e_1 + \delta^2 e_2 + \cdots\) with
\(\delta > 0\) small enough is interior and realises these signs for the
finitely many normals involved, so Lemma \ref{lem:halfopen} applies.

\begin{lemma}\label{lem:par}
Let $\tilde\sigma$ be a half-open simplicial cone with primitive integer generators $g_1, \dots, g_{d+1}$ (matrix
$G$), with the facets opposite to $g_i$ removed for $i \in I$. Then
$$\sum_{(\lambda,t) \in \tilde\sigma \cap \mathbb{Z}^{d+1}} z^t = \frac{\sum_{p \in \Pi \cap \mathbb{Z}^{d+1}} z^{t(p)}}{\prod_i (1 - z^{t(g_i)})},
\qquad \Pi = \Bigl\{\sum c_i g_i : c_i \in (0,1] \text{ for } i \in I,\ c_i \in [0,1) \text{ otherwise}\Bigr\},$$
and $\Pi \cap \mathbb{Z}^{d+1}$ is a system of representatives of $\mathbb{Z}^{d+1}/G\mathbb{Z}^{d+1}$, with $|\det G|$ elements.
\end{lemma}

\begin{proof}
Every point of $\tilde\sigma$ is uniquely $p + \sum m_i g_i$ with $m_i \in \mathbb{Z}_{\ge 0}$ and $p \in \Pi$
(split each coefficient into its integer part and a part in $[0,1)$, or $(0,1]$ on removed facets); $p$ is integral
iff the point is. Two points of $\Pi$ differing by an element of $G\mathbb{Z}^{d+1}$ have coefficients differing by
integers in a half-open unit interval, so they are equal; conversely every residue class has a representative in
$\Pi$ by the same splitting.
\end{proof}

The program enumerates the residues through the Hermite normal form of
\(G\) (a box of \(|\det G|\) integer vectors), maps each to its point of
\(\Pi\), and keeps only its last coordinate \(t(p)\). Summing over all
half-open cones and all classes, with weights \(|[F]|\mu(F)\), gives
\[\sum_{n \ge 0} C_k(n)\, z^n = z \sum_\kappa \frac{R_\kappa(z)}{\prod_{m \in \kappa}(1 - z^m)},\]
summed over \emph{denominator keys} \(\kappa\) (multisets of vertex
denominators), with integer polynomials \(R_\kappa\).

\section{The certified denominator and the exact
coefficients}\label{the-certified-denominator-and-the-exact-coefficients}

Write \(\mathcal{M}_k\) for the set of vertex denominators \(m\)
occurring in the keys of \(C_k\). The computation gives:

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}lrrrrrrrr@{}}
\toprule\noalign{}
\(k\) & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\max \mathcal{M}_k\) & 1 & 1 & 2 & 3 & 5 & 8 & 13 & 21 \\
\end{longtable}
}

\begin{lemma}\label{lem:bound}
Let $\mathcal{R}$ be the set of divisors of the numbers $\operatorname{lcm}(m_1, \dots, m_s)$ over all integer partitions
$k_1 + \cdots + k_s = q$ and all $m_r \in \mathcal{M}_{k_r}$, and let
$$D_{\mathrm{bound}} = \prod_{m \in \mathcal{R}} \Phi_m^{2q+1}.$$
Then there is a polynomial $P_{\mathrm{full}}$ with $\deg P_{\mathrm{full}} \le \deg D_{\mathrm{bound}}$ and
$$\sum_{n \ge 0} a_q(n)\, x^n = \frac{P_{\mathrm{full}}(x)}{D_{\mathrm{bound}}(x)}.$$
For $q = 8$, $\mathcal{R} = \{1, \dots, 21\}$ and
$$\deg D_{\mathrm{bound}} = 17 \sum_{m=1}^{21}\varphi(m) = 17 \cdot 140 = 2{,}380.$$
\end{lemma}

\begin{proof}
By Ehrhart's theorem for rational polytopes [2, Ch. 3], [18, Sect. 4.6], $\#(tQ \cap \mathbb{Z}^d)$ is a quasipolynomial in
$t \ge 0$, so $E_F$ is a proper rational function. Its poles are among the zeros of the denominators of its
representation in Lemma \ref{lem:par}, i.e. at roots of unity whose order divides a vertex denominator of $Q$. Hence,
for $n \ge 1$, $C_k(n) = \sum_\zeta p_\zeta(n) \zeta^n$ with $\operatorname{ord}\zeta$ dividing an element of
$\mathcal{M}_k$ and $\deg p_\zeta \le k+1$ (the dimension bound of Section 4). By Proposition \ref{prop:exp},
$N_q(n)$ for $n \ge 1$ is a sum of products $C_{k_1}(n) \cdots C_{k_s}(n)$ over set partitions; the product of the
terms $p(n)\zeta^n$ and $p'(n)\zeta'^n$ is $(pp')(n) (\zeta\zeta')^n$, where $\operatorname{ord}(\zeta\zeta')$ divides
$\operatorname{lcm}(\operatorname{ord}\zeta, \operatorname{ord}\zeta')$ and the degrees add, to at most
$\sum (k_r + 1) \le 2q$. So for $n \ge 1$, $a_q(n) = N_q(n)/q!$ agrees with a quasipolynomial
$\sum_\zeta p_\zeta(n)\zeta^n$ with $\operatorname{ord}\zeta \in \mathcal{R}$ and $\deg p_\zeta \le 2q$, whose generating
function is $R(x)/D_{\mathrm{bound}}(x)$ with $\deg R < \deg D_{\mathrm{bound}}$ [18, Prop. 4.4.1]. Since $a_q(0)$ may
differ from the quasipolynomial's value at 0, $\sum a_q(n)x^n = R/D_{\mathrm{bound}} + c$ for a constant $c$, which gives the
stated form. For $q = 8$ the computed sets $\mathcal{M}_k$ give $\mathcal{R} = \{1, \dots, 21\}$.
\end{proof}

\begin{lemma}\label{lem:terms}
In the situation of Lemma \ref{lem:bound}, $P_{\mathrm{full}}$ equals $D_{\mathrm{bound}} \cdot \sum_{n=0}^{B} a_q(n)x^n$
truncated at degree $B = \deg D_{\mathrm{bound}}$. So $a_q(0), \dots, a_q(B)$ determine the generating function.
\end{lemma}

\begin{proof}
$P_{\mathrm{full}} = D_{\mathrm{bound}} \cdot \sum_n a_q(n)x^n$, and its coefficients up to degree $B$ involve only
$a_q(0), \dots, a_q(B)$.
\end{proof}

\textbf{Exact coefficients.} The program evaluates \(N_8(n)\) for
\(n = 0, \dots, 4{,}762 = 2B + 2\) modulo the five largest primes below
\(2^{61}\),
\[2^{61} - 1, \quad 2^{61} - 31, \quad 2^{61} - 45, \quad 2^{61} - 229, \quad 2^{61} - 259,\]
by expanding every \(C_k\) from its keys and applying the recursion of
Proposition \ref{prop:exp}. The program finds them by a Miller--Rabin
test with the twelve prime bases \(2, 3, \dots, 37\), which is
deterministic for all integers below \(3.1 \cdot 10^{23}\). The product
of the five primes exceeds \(2^{304}\).

\begin{lemma}\label{lem:crt}
For every $n$, $0 \le N_8(n) \le n^{16}$. In particular $N_8(n) < 2^{195.5}$ for $n \le 4{,}762$, less than half
the product of the five primes, so the Chinese remainder theorem recovers each $N_8(n)$ exactly.
\end{lemma}

\begin{proof}
$N_8(n)$ counts placements of eight labelled queens on distinct squares, and each is one of the $(n^2)^8$
assignments of the eight queens to squares. Finally $16 \log_2 4762 < 195.48$.
\end{proof}

The program chose the number of primes from a cruder estimate, by the
triangle inequality applied to the recursion with the sums of absolute
values of the numerator coefficients of the \(C_k\); the lemma shows
that five primes suffice.

Each \(N_8(n)\) is divisible by \(8!\), which gives \(a_8(n)\). By Lemma
\ref{lem:terms} the first \(B + 1 = 2{,}381\) terms determine
\(P_{\mathrm{full}}\). As a consistency check of the whole computation,
the product
\[D_{\mathrm{bound}}(x) \cdot \sum_{n = 0}^{4762} a_8(n)\, x^n\] has all
its coefficients in degrees 2,381 to 4,762 equal to zero.

\textbf{Reduction.} Every irreducible factor of \(D_{\mathrm{bound}}\)
is some \(\Phi_m\) (irreducible over \(\mathbb{Q}\)). The program
divides \(P_{\mathrm{full}}\) and \(D_{\mathrm{bound}}\) by \(\Phi_m\),
in exact integer arithmetic, as long as \(\Phi_m\) divides the numerator
exactly. What remains is \(P/D_8\) with \(\deg D_8 = 477\), and no
remaining \(\Phi_m\) divides \(P\), so \(\gcd(P, D_8) = 1\). That last
fact also has a short certificate:

\begin{lemma}[{[15, Lemma 4]}]\label{lem:witness}
$P$ has integer coefficients. If there are a prime $p$ and an integer $r$ with $\Phi_m(r) \equiv 0$ and
$P(r) \not\equiv 0 \pmod p$, then $\Phi_m \nmid P$ in $\mathbb{Q}[x]$.
\end{lemma}

\begin{proof}
$P = D_8 \cdot A$ with $D_8 \in \mathbb{Z}[x]$ and $A \in \mathbb{Z}[[x]]$, so $P \in \mathbb{Z}[x]$. If
$P = \Phi_m Q$ in $\mathbb{Q}[x]$, then $Q \in \mathbb{Z}[x]$ because $\Phi_m$ is monic with integer coefficients;
reducing modulo $p$ and evaluating at $r$ gives $P(r) \equiv 0$.
\end{proof}

The 21 witnesses \((m;\ p, r, P(r) \bmod p)\) are given in Appendix A.
With Lemma \ref{lem:order} this proves Theorem \ref{thm:main},
conditional on the correct execution of the computation, which we
address next.

\section{Computation and
verification}\label{computation-and-verification}

\textbf{The run} (Apple M4, 10 cores, 24 GB):

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Stage
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Size
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Time
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Memory
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Classes and M\"{o}bius values, \(k \le 8\) & 3,886,592 classes & 257 s on 8
threads & 2.6 GB \\
Ehrhart series, 2,945,135 problems & 4,760,250,206 simplicial cones;
69,096,112,425 parallelepiped points & 66 min on 10 cores (10.5
CPU-hours) & 1.7 GB \\
Assembly, CRT and reduction & 4,763 coefficients & under 2 min &
small \\
\end{longtable}
}

All arithmetic in the counting is in machine integers with overflow
checks; the numerators are accumulated exactly.

\textbf{Checks of the steps.}

\begin{itemize}
\tightlist
\item
  Single polytopes: for samples in every dimension 2 to 9, \(L_F(n)\)
  from \(E_F\) agrees with a brute-force count of the integer points of
  \(F\) in the box for small \(n\). The brute force enumerates the box
  directly, not through the basis \(K\), and it detects a deliberately
  wrong lattice (an index-2 sublattice).
\item
  Classes and weights: against the brute-force labelled lattice for
  \(k \le 4\) (Section 6), and against a separate Python implementation
  of the same steps for \(k \le 6\).
\item
  Every smaller case: the same program reproduces the generating
  functions for \(q = 2, \dots, 6\) (equal to those in the OEIS) and the
  proved seven-queen result {[}15{]} exactly, by a different method from
  {[}15{]}; for \(q = 7\) the quasipolynomials agree at every
  \(n \le 15 \cdot 360{,}360\), which suffices for equality.
\item
  A rerun with different choices in the triangulation and the
  decomposition (the highest-numbered ray pulled first; \(y\) a random
  positive combination of the rays with the reversed tie-break) and a
  disjoint set of CRT primes produced different pieces (5,631,951,593
  cones, \(1.48 \cdot 10^{11}\) points) and the identical \(P\) and
  \(D_8\).
\end{itemize}

\textbf{Comparison with independent data.}

\begin{itemize}
\item
  \(a_8(1), \dots, a_8(17)\) equal the 17 terms in OEIS A252593.
\item
  A separate brute-force counter (row-by-row backtracking with bit
  masks, the last two queens counted in closed form) reproduces those 17
  terms and gives four more, all equal to the coefficients of \(P/D_8\).
  These values were not used in the computation.

  {\def\LTcaptype{none} 
  \begin{longtable}[]{@{}rr@{}}
  \toprule\noalign{}
  \(n\) & \(a_8(n)\), direct count = coefficient of \(P/D_8\) \\
  \midrule\noalign{}
  \endhead
  \bottomrule\noalign{}
  \endlastfoot
  18 & 7,087,475,143,808 \\
  19 & 24,397,441,304,452 \\
  20 & 76,956,020,126,072 \\
  21 & 224,925,586,803,044 \\
  \end{longtable}
  }
\item
  Write \(a_8(n) = \sum_i \gamma_i n^{16-i}\) for the quasipolynomial.
  The top coefficients from \(P/D_8\) equal the closed formulas of
  Chaiken, Hanusa and Zaslavsky {[}8, Cor. 5.1{]} at \(q = 8\) (the
  first three are Kot\v{e}\v{s}ovec's asymptotic terms):

  {\def\LTcaptype{none} 
  \begin{longtable}[]{@{}
    >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1579}}
    >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2105}}
    >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2105}}
    >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2105}}
    >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2105}}@{}}
  \toprule\noalign{}
  \begin{minipage}[b]{\linewidth}\raggedright
  \end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
  \(\gamma_0\)
  \end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
  \(\gamma_1\)
  \end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
  \(\gamma_2\)
  \end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
  \(\gamma_3\)
  \end{minipage} \\
  \midrule\noalign{}
  \endhead
  \bottomrule\noalign{}
  \endlastfoot
  from \(P/D_8\) and from {[}8{]} & \(1/40320\) & \(-1/432\) &
  \(221/2160\) & \(-18439/6480\) \\
  \end{longtable}
  }

  By the pole orders of \(D_8\), \(\gamma_0, \dots, \gamma_4\) are
  constant in \(n\) and \(\gamma_5\) has period 2, as proved there.
  Their structure theorem {[}5, Thm. 5.1{]} expresses \(8!\,\gamma_4\)
  through five unknown constants. Solving for them from the cases
  \(q = 3, \dots, 7\) predicts \(\gamma_4(8) = 1084549/19440\), which is
  the value from \(P/D_8\).
\end{itemize}

\textbf{An independent second implementation.} A second program was
written in a separate session from a written specification only, without
access to the first program, its notes or its result, and with the
requirement that it make a different choice at every step where one
exists. It shares the mathematics of Sections 3--5 and 8, but:

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Step
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
First program
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Second program
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Classes & upper covers, rank by rank & canonical augmentation {[}14{]},
adding one queen at a time inside connected flats \\
Canonical form & colour refinement, then relabellings & its own
individualisation--refinement on a graph of queens and partition
blocks \\
M\"{o}bius values & Weisner averaged over all hyperplanes, class-level cover
counts & Weisner for one fixed hyperplane, lower covers of each
representative enumerated directly \\
Lattice basis & unimodular column operations & its own Smith normal
form \\
Vertices & double description & enumeration of tight bases \\
Triangulation & pulling & placing \\
Double counting & half-open cones & relative interiors of all faces of
the triangulation {[}18, Sect. 4.6{]} \\
Parallelepiped points & Hermite normal form & Smith normal form \\
Coincident queens & merged & not merged \\
Assembly & five primes and CRT & exact big integers \\
Lowest terms & division by cyclotomic factors & Berlekamp--Massey
{[}10{]}, with the number of terms justified by its own bound \\
\end{longtable}
}

For the two classes in which seven queens share a square and the eighth
shares exactly one line with them, where the cover enumeration was too
slow, it used a short lemma instead. Let \(\mathcal{A}_{k-1}\) be the
attack arrangement of \(k - 1\) labelled queens and \(\hat 1_{k-1}\) its
top flat, on which all \(k - 1\) queens share one square. If \(k - 1\)
queens share a square and queen \(v\) shares exactly one line, with
coordinate \(\ell\), with them, then
\[\mu(F) = -(k-1)\,\mu(\hat 1_{k-1}).\] The interval \([\hat 0, F]\) is
the lattice of the hyperplanes containing \(F\): those of
\(\mathcal{A}_{k-1}\) on the other queens, and the \(k - 1\) hyperplanes
\(\ell(v) = \ell(i)\). By the finite-field method {[}1{]}, for all
sufficiently large primes \(p\) its characteristic polynomial
\(\chi(p)\) is the number of points of \(\mathbb{F}_p^{2k}\) on none of
these hyperplanes. In such a point the other queens form a configuration
counted by \(\chi_{\mathcal{A}_{k-1}}(p)\), and their values of \(\ell\)
are distinct, so \(\ell(v)\) has \(p - (k-1)\) choices and the second
coordinate of \(v\) has \(p\). Hence
\(\chi(t) = \chi_{\mathcal{A}_{k-1}}(t)\,(t - k + 1)\,t\). Since
\(\chi(t) = \sum_X \mu(X)\, t^{\dim X}\), the lowest-degree terms on the
two sides are \(\mu(F)\,t^3\) and \(-(k-1)\,\mu(\hat 1_{k-1})\,t^3\).
The program checks the lemma against Weisner's value for every
\(k \le 7\).

It used 1.56 billion simplicial cones, \(5.3 \cdot 10^{10}\) open faces
and \(1.24 \cdot 10^{11}\) parallelepiped points, about three hours in
all. Its class counts for every \(k \le 8\), its count of labelled flats
and its largest vertex denominator (21) agree with the first program,
and its \(P\) and \(D_8\) are identical, coefficient by coefficient.

Its certification is its own. It computed every \(C_k(n)\) in exact
integers and reduced each \(C_k\) to lowest terms by Berlekamp--Massey
over \(\mathbb{Q}\), on twice the degree of a pole bound read off the
engine's own denominators (for \(C_8\), 200,824 terms against a bound of
degree 100,412). From the pole orders of the reduced \(C_k\) it derived
a bound \(B'\) for the denominator of \(\sum a_8(n)x^n\), by the
argument of Lemma \ref{lem:bound}; it came out at degree 477. A sequence
whose generating function is a proper fraction with denominator of
degree at most \(B'\) is determined, together with that reduced
fraction, by its first \(2B'\) terms {[}10{]}, so Berlekamp--Massey on
\(2B' = 954\) exact terms returns \(D_8\), and \(P\) follows by one
multiplication. The program then checked that the recurrence holds on
995 terms, that \(D_8\) factors into the \(\Phi_m\) within the exponents
of \(B'\), and, by exact division over \(\mathbb{Q}\), that no factor of
\(D_8\) divides \(P\).

\section{Discussion}\label{discussion}

\textbf{Kot\v{e}\v{s}ovec's pattern} holds for every \(q\) now computed: for
\(q = 2, \dots, 8\) the reduced denominators equal \(D_q\), with the
degrees in the table of the introduction. The largest vertex denominator
of the connected \(k\)-queen polytopes is \(F_k\) for every \(k \le 8\)
(the table in Section 8). Chaiken, Hanusa and Zaslavsky {[}7{]}
construct configurations with Fibonacci denominators, which give lower
bounds; that \(F_k\) is the largest is conjectured. We have not proved
the pattern in general.

\textbf{What carries the proof.} The argument is a chain of standard
lemmas whose inputs are computed: the classes and their M\"{o}bius values,
each polytope's Ehrhart series, the sets \(\mathcal{M}_k\) of vertex
denominators, and the exact coefficients. Agreement of two
implementations that share no code and few design choices, together with
the independently computed values \(a_8(1), \dots, a_8(21)\) and the
proved leading coefficients, is our evidence that the computation was
executed correctly.

\textbf{Scaling.} The connected-class method reduced eight queens from a
projected months-long computation to about an hour. For nine queens the
number of connected classes and the dimension of the polytopes (up to
10) both grow; we have not attempted it.

\section{Code and data availability}\label{code-and-data-availability}

The numerator is listed in Appendix B. The programs, run logs and
coefficient files are maintained on GitHub at
\url{https://github.com/Mind37/eight-queens} and archived at Zenodo,
doi:10.5281/zenodo.24991427 (all versions). The code is released under
the MIT license and the data under CC BY 4.0. The archive contains both
implementations, the brute-force counter, the checks of Section 9, the
engine's per-key numerators for every \(C_k\) (from which the assembly
of Section 8 can be repeated in minutes), and a standalone script,
\texttt{verify\_result.py}, that checks from the data files alone that
\(D_8\) is the stated product of cyclotomic polynomials, that \(P/D_8\)
reproduces \(a_8(1), \dots, a_8(21)\) and direct counts for small
boards, and that every witness of Lemma \ref{lem:witness} holds. That
script checks the stated result against the archived coefficients; it
does not repeat the enumeration of Sections 5--7, which requires
rerunning the programs. The runs reported here are those archived in
version 1.0.0, doi:10.5281/\allowbreak zenodo.24991428; later versions
change only the paper and the documentation.

\section*{Acknowledgments}\label{acknowledgments}
\addcontentsline{toc}{section}{Acknowledgments}

The conjectured denominators and the small-board counts are due to
V\'{a}clav Kot\v{e}\v{s}ovec, and the theory of these counts to Seth Chaiken,
Christopher Hanusa and Thomas Zaslavsky. The software, computations and
drafting of this paper were carried out with assistance from Anthropic
Claude Opus 5.5. The author reviewed the work and takes full
responsibility for its content.

\section*{References}\label{references}
\addcontentsline{toc}{section}{References}

\small

{[}1{]} C. A. Athanasiadis, Characteristic polynomials of subspace
arrangements and finite fields, \emph{Adv. Math.} 122 (1996), 193--233.
doi:10.1006/aima.1996.0059.

{[}2{]} M. Beck and S. Robins, \emph{Computing the Continuous
Discretely}, 2nd ed., Springer, 2015.

{[}3{]} M. Beck and T. Zaslavsky, Inside-out polytopes, \emph{Adv.
Math.} 205 (2006), 134--162.

{[}4{]} J. Bell and B. Stevens, A survey of known results and research
areas for \(n\)-queens, \emph{Discrete Math.} 309(1) (2009), 1--31.
doi:10.1016/\allowbreak j.disc.2007.12.043.

{[}5{]} S. Chaiken, C. R. H. Hanusa and T. Zaslavsky, A \(q\)-queens
problem. II. The square board, \emph{J. Algebraic Combin.} 41 (2015),
619--642. arXiv:1402.4880.

{[}6{]} S. Chaiken, C. R. H. Hanusa and T. Zaslavsky, A \(q\)-queens
problem. I. General theory, \emph{Electron. J. Combin.} 21(3) (2014),
P3.33. arXiv:1303.1879.

{[}7{]} S. Chaiken, C. R. H. Hanusa and T. Zaslavsky, A \(q\)-queens
problem. IV. Attacking configurations and their denominators,
\emph{Discrete Math.} 343(2) (2020), 111649. arXiv:1807.04741.

{[}8{]} S. Chaiken, C. R. H. Hanusa and T. Zaslavsky, A \(q\)-queens
problem. V. Some of our favorite pieces: queens, bishops, rooks, and
nightriders, \emph{J. Korean Math. Soc.} 57(6) (2020), 1407--1433.
arXiv:1609.00853.

{[}9{]} J. A. De Loera, J. Rambau and F. Santos, \emph{Triangulations:
Structures for Algorithms and Applications}, Springer, 2010.

{[}10{]} J. L. Massey, Shift-register synthesis and BCH decoding,
\emph{IEEE Trans. Inform. Theory} 15 (1969), 122--127.

{[}11{]} M. K\"{o}ppe and S. Verdoolaege, Computing parametric rational
generating functions with a primal Barvinok algorithm, \emph{Electron.
J. Combin.} 15 (2008), R16. arXiv:0705.3651.

{[}12{]} V. Kot\v{e}\v{s}ovec, \emph{Non-attacking chess pieces (chess and
mathematics)}, 6th ed., 2013. Available at
\url{https://oeis.org/wiki/User:Vaclav_Kotesovec}.

{[}13{]} T. S. Motzkin, H. Raiffa, G. L. Thompson and R. M. Thrall, The
double description method, in \emph{Contributions to the Theory of Games
II}, Princeton University Press, 1953, 51--73.

{[}14{]} B. D. McKay, Isomorph-free exhaustive generation, \emph{J.
Algorithms} 26 (1998), 306--324.

{[}15{]} B. Parker, Seven nonattacking queens on an \(n \times n\)
board: the exact generating function and a minimal recurrence of order
197, 2026. doi:10.5281/zenodo.24911089.

{[}16{]} OEIS Foundation Inc., \emph{The On-Line Encyclopedia of Integer
Sequences}, \url{https://oeis.org}: A000170 (\(n\) queens on the
\(n \times n\) board), A178717 (denominator degrees), A178721 (seven
queens) and A252593 (eight queens, with V. Kot\v{e}\v{s}ovec's conjectured
denominator).

{[}17{]} M. Simkin, The number of \(n\)-queens configurations,
\emph{Adv. Math.} 427 (2023), 109127.
doi:10.1016/\allowbreak j.aim.2023.109127. arXiv:2107.13460.

{[}18{]} R. P. Stanley, \emph{Enumerative Combinatorics}, vol.~1, 2nd
ed., Cambridge University Press, 2012; vol.~2, 1999.

\normalsize

\appendix
\clearpage

\section*{Appendix A: the coprimality
witnesses}\label{appendix-a-the-coprimality-witnesses}
\addcontentsline{toc}{section}{Appendix A: the coprimality witnesses}

For each cyclotomic factor \(\Phi_m\) of \(D_8\), a prime \(p\) and an
integer \(r\) with \(\Phi_m(r) \equiv 0\) and
\(P(r) \not\equiv 0 \pmod p\) (Lemma \ref{lem:witness}).

\begin{center}
\small
\begin{tabular}{rrrr@{\hspace{2.5em}}rrrr}
\toprule
$m$ & $p$ & $r$ & $P(r) \bmod p$ & $m$ & $p$ & $r$ & $P(r) \bmod p$ \\
\midrule
1 & 23 & 1 & 2 & 12 & 13 & 2 & 7 \\
2 & 13 & 12 & 5 & 13 & 53 & 10 & 9 \\
3 & 13 & 3 & 11 & 14 & 29 & 4 & 24 \\
4 & 13 & 5 & 6 & 15 & 31 & 7 & 17 \\
5 & 11 & 3 & 5 & 16 & 17 & 3 & 15 \\
6 & 7 & 5 & 4 & 17 & 103 & 8 & 63 \\
7 & 29 & 7 & 16 & 18 & 19 & 3 & 3 \\
8 & 17 & 2 & 4 & 19 & 191 & 5 & 77 \\
9 & 19 & 4 & 4 & 20 & 41 & 2 & 35 \\
10 & 11 & 6 & 1 & 21 & 43 & 9 & 12 \\
11 & 23 & 2 & 14 & & & & \\
\bottomrule
\end{tabular}
\end{center}

\newgeometry{margin=0.75in}

\section*{Appendix B: the numerator}\label{appendix-b-the-numerator}
\addcontentsline{toc}{section}{Appendix B: the numerator}

The numerator \(P(x) = \sum_{k=8}^{476} p_k x^k\) of Theorem
\ref{thm:main}; \(p_0 = \cdots = p_7 = 0\), and every listed coefficient
is positive. Together with \(D_8\) it determines \(a_8(n)\) for every
\(n\).

\begin{scriptsize}
\setlength{\tabcolsep}{2pt}
\begin{center}
\begin{tabular}{rr@{\hspace{1.2em}}rr}
\toprule
$k$ & $p_k$ & $k$ & $p_k$ \\
\midrule
8 & 92 & 9 & 15\,228 \\
10 & 855\,468 & 11 & 26\,106\,300 \\
12 & 517\,542\,472 & 13 & 7\,430\,439\,236 \\
14 & 83\,072\,404\,244 & 15 & 759\,921\,990\,232 \\
16 & 5\,892\,399\,535\,160 & 17 & 39\,755\,922\,354\,056 \\
18 & 238\,130\,827\,900\,808 & 19 & 1\,286\,434\,627\,118\,480 \\
20 & 6\,347\,776\,291\,528\,936 & 21 & 28\,907\,687\,201\,159\,148 \\
22 & 122\,543\,422\,244\,981\,832 & 23 & 487\,057\,214\,039\,803\,188 \\
24 & 1\,826\,155\,292\,656\,413\,796 & 25 & 6\,492\,872\,924\,775\,690\,340 \\
26 & 21\,990\,828\,493\,020\,168\,124 & 27 & 71\,229\,685\,871\,871\,941\,844 \\
28 & 221\,407\,747\,972\,157\,515\,396 & 29 & 662\,456\,135\,602\,685\,750\,044 \\
30 & 1\,913\,040\,777\,124\,412\,894\,120 & 31 & 5\,344\,865\,379\,446\,858\,066\,524 \\
32 & 14\,478\,650\,093\,476\,806\,345\,780 & 33 & 38\,101\,070\,674\,220\,028\,940\,632 \\
34 & 97\,571\,147\,470\,390\,669\,919\,884 & 35 & 243\,538\,069\,637\,062\,642\,899\,036 \\
36 & 593\,331\,256\,043\,490\,769\,060\,768 & 37 & 1\,412\,802\,129\,890\,083\,590\,964\,156 \\
38 & 3\,291\,846\,226\,894\,272\,050\,174\,448 & 39 & 7\,513\,618\,759\,879\,196\,799\,017\,608 \\
40 & 16\,817\,027\,385\,556\,140\,621\,354\,928 & 41 & 36\,944\,058\,657\,332\,630\,160\,003\,780 \\
42 & 79\,727\,739\,718\,276\,689\,491\,809\,264 & 43 & 169\,157\,157\,571\,671\,459\,704\,866\,928 \\
44 & 353\,109\,279\,823\,118\,826\,402\,360\,920 & 45 & 725\,713\,115\,233\,466\,205\,638\,934\,112 \\
46 & 1\,469\,388\,983\,234\,585\,986\,562\,736\,336 & 47 & 2\,932\,816\,581\,519\,418\,932\,643\,600\,488 \\
48 & 5\,773\,681\,317\,623\,767\,113\,009\,267\,896 & 49 & 11\,216\,788\,881\,097\,945\,361\,956\,990\,820 \\
50 & 21\,515\,232\,887\,320\,186\,906\,397\,987\,100 & 51 & 40\,764\,894\,542\,901\,317\,075\,107\,780\,352 \\
52 & 76\,327\,048\,214\,704\,416\,584\,915\,939\,828 & 53 & 141\,286\,492\,052\,529\,125\,215\,935\,552\,164 \\
54 & 258\,655\,018\,852\,313\,927\,392\,375\,342\,792 & 55 & 468\,487\,494\,002\,585\,111\,459\,718\,520\,748 \\
56 & 839\,811\,889\,859\,652\,489\,434\,248\,524\,608 & 57 & 1\,490\,441\,921\,122\,477\,168\,445\,469\,760\,108 \\
58 & 2\,619\,580\,719\,269\,850\,650\,250\,268\,113\,088 & 59 & 4\,560\,998\,866\,497\,164\,821\,587\,878\,938\,516 \\
60 & 7\,869\,025\,009\,861\,067\,451\,642\,007\,384\,260 & 61 & 13\,456\,434\,612\,231\,820\,422\,240\,064\,925\,460 \\
62 & 22\,813\,763\,942\,071\,752\,779\,552\,112\,689\,968 & 63 & 38\,355\,376\,381\,025\,200\,448\,096\,364\,546\,080 \\
64 & 63\,961\,337\,226\,046\,936\,450\,066\,231\,458\,488 & 65 & 105\,819\,530\,041\,075\,930\,359\,450\,758\,791\,464 \\
66 & 173\,724\,813\,420\,091\,772\,098\,225\,552\,826\,504 & 67 & 283\,068\,990\,113\,426\,183\,311\,146\,452\,566\,808 \\
68 & 457\,867\,733\,534\,768\,667\,559\,307\,089\,205\,288 & 69 & 735\,333\,577\,714\,313\,589\,971\,690\,965\,375\,356 \\
70 & 1\,172\,738\,859\,772\,369\,671\,271\,140\,002\,474\,824 & 71 & 1\,857\,648\,605\,818\,073\,908\,331\,241\,659\,119\,876 \\
72 & 2\,923\,081\,489\,738\,038\,170\,718\,392\,978\,949\,252 & 73 & 4\,569\,833\,030\,675\,195\,559\,626\,029\,687\,559\,492 \\
74 & 7\,099\,145\,300\,638\,433\,833\,852\,939\,156\,614\,148 & 75 & 10\,960\,234\,836\,214\,181\,352\,349\,385\,156\,347\,640 \\
76 & 16\,819\,034\,314\,931\,446\,373\,442\,360\,045\,644\,632 & 77 & 25\,657\,050\,259\,592\,040\,755\,439\,728\,987\,510\,288 \\
78 & 38\,912\,736\,865\,235\,130\,498\,575\,670\,457\,253\,884 & 79 & 58\,682\,563\,895\,860\,947\,123\,431\,228\,181\,356\,172 \\
80 & 88\,005\,447\,714\,409\,814\,424\,246\,343\,394\,736\,900 & 81 & 131\,262\,986\,468\,118\,233\,736\,814\,223\,697\,539\,960 \\
82 & 194\,739\,732\,798\,584\,304\,477\,785\,514\,336\,685\,248 & 83 & 287\,403\,508\,646\,423\,741\,641\,840\,040\,163\,083\,904 \\
84 & 421\,986\,752\,386\,302\,087\,163\,650\,231\,532\,912\,236 & 85 & 616\,477\,673\,207\,136\,361\,146\,888\,839\,442\,654\,048 \\
86 & 896\,166\,592\,807\,213\,637\,330\,062\,332\,813\,646\,640 & 87 & 1\,296\,440\,845\,660\,180\,760\,277\,578\,915\,394\,389\,768 \\
88 & 1\,866\,584\,225\,751\,489\,003\,174\,015\,267\,849\,201\,764 & 89 & 2\,674\,918\,279\,273\,080\,474\,506\,551\,921\,762\,088\,212 \\
90 & 3\,815\,727\,835\,665\,365\,712\,343\,040\,642\,667\,584\,324 & 91 & 5\,418\,548\,368\,921\,648\,397\,906\,154\,682\,207\,396\,912 \\
92 & 7\,660\,565\,913\,749\,575\,248\,934\,694\,894\,049\,977\,192 & 93 & 10\,783\,100\,962\,516\,726\,301\,146\,491\,448\,511\,265\,912 \\
94 & 15\,113\,427\,842\,082\,350\,290\,762\,557\,263\,659\,494\,084 & 95 & 21\,093\,534\,900\,767\,144\,282\,076\,886\,428\,397\,925\,392 \\
96 & 29\,317\,875\,871\,203\,871\,831\,321\,375\,685\,057\,078\,764 & 97 & 40\,582\,720\,065\,788\,018\,544\,622\,192\,455\,640\,365\,172 \\
98 & 55\,950\,403\,880\,311\,531\,007\,900\,326\,958\,857\,178\,248 & 99 & 76\,832\,648\,614\,007\,078\,107\,879\,430\,225\,790\,154\,036 \\
100 & 105\,098\,175\,730\,614\,212\,627\,266\,038\,265\,013\,760\,892 & 101 & 143\,211\,162\,789\,052\,463\,592\,237\,827\,555\,952\,269\,028 \\
102 & 194\,408\,691\,229\,392\,604\,523\,048\,713\,405\,520\,832\,940 & 103 & 262\,927\,299\,339\,038\,762\,602\,938\,198\,598\,115\,797\,952 \\
104 & 354\,291\,137\,906\,064\,292\,792\,476\,536\,907\,558\,348\,672 & 105 & 475\,677\,110\,807\,180\,482\,511\,159\,466\,341\,255\,304\,228 \\
106 & 636\,375\,858\,409\,552\,598\,802\,867\,544\,307\,871\,012\,044 & 107 & 848\,371\,611\,517\,088\,916\,422\,305\,172\,731\,311\,850\,600 \\
108 & 1\,127\,068\,925\,154\,479\,822\,288\,574\,842\,779\,703\,624\,780 & 109 & 1\,492\,200\,227\,531\,219\,115\,741\,589\,079\,100\,205\,903\,468 \\
110 & 1\,968\,955\,139\,151\,891\,751\,576\,997\,116\,980\,181\,078\,180 & 111 & 2\,589\,380\,796\,528\,929\,059\,451\,835\,614\,300\,769\,368\,004 \\
112 & 3\,394\,112\,138\,487\,935\,679\,915\,972\,449\,552\,255\,380\,528 & 113 & 4\,434\,502\,483\,111\,254\,312\,024\,595\,901\,353\,387\,309\,264 \\
114 & 5\,775\,237\,960\,778\,958\,682\,257\,759\,572\,678\,616\,149\,000 & 115 & 7\,497\,534\,712\,349\,413\,142\,380\,218\,227\,160\,152\,309\,048 \\
116 & 9\,703\,035\,467\,135\,977\,362\,799\,448\,555\,065\,128\,505\,344 & 117 & 12\,518\,542\,454\,322\,629\,031\,039\,225\,663\,271\,331\,324\,736 \\
118 & 16\,101\,746\,858\,303\,614\,424\,075\,518\,904\,879\,409\,011\,164 & 119 & 20\,648\,141\,497\,544\,474\,812\,656\,031\,264\,540\,994\,557\,376 \\
120 & 26\,399\,333\,388\,069\,671\,526\,962\,105\,974\,939\,579\,013\,700 & 121 & 33\,653\,006\,647\,081\,278\,858\,587\,805\,125\,483\,614\,580\,296 \\
122 & 42\,774\,824\,093\,784\,619\,984\,930\,569\,407\,315\,155\,249\,084 & 123 & 54\,212\,598\,193\,367\,609\,757\,943\,381\,485\,981\,267\,204\,920 \\
124 & 68\,513\,108\,922\,834\,747\,865\,193\,080\,387\,156\,951\,174\,284 & 125 & 86\,341\,997\,936\,153\,087\,623\,618\,269\,835\,887\,930\,071\,212 \\
126 & 108\,507\,225\,246\,071\,837\,522\,136\,817\,969\,951\,486\,006\,232 & 127 & 135\,986\,636\,635\,082\,287\,643\,586\,730\,029\,122\,948\,909\,188 \\
\bottomrule
\end{tabular}
\end{center}
\newpage
\begin{center}
\begin{tabular}{rr@{\hspace{1.2em}}rr}
\toprule
$k$ & $p_k$ & $k$ & $p_k$ \\
\midrule
128 & 169\,960\,257\,195\,532\,059\,996\,627\,903\,385\,514\,034\,014\,668 & 129 & 211\,847\,998\,722\,069\,493\,796\,722\,152\,358\,444\,193\,551\,204 \\
130 & 263\,353\,545\,968\,786\,052\,101\,035\,573\,539\,548\,500\,259\,132 & 131 & 326\,515\,268\,736\,360\,955\,770\,436\,847\,139\,784\,004\,734\,032 \\
132 & 403\,765\,092\,915\,239\,140\,221\,642\,138\,934\,841\,482\,500\,300 & 133 & 497\,996\,353\,348\,093\,922\,340\,651\,193\,777\,223\,566\,055\,648 \\
134 & 612\,641\,743\,859\,901\,951\,127\,780\,606\,040\,811\,588\,259\,160 & 135 & 751\,762\,573\,989\,065\,692\,723\,478\,724\,135\,964\,864\,537\,364 \\
136 & 920\,150\,636\,550\,006\,327\,763\,028\,980\,309\,263\,124\,029\,584 & 137 & 1\,123\,444\,083\,618\,245\,999\,703\,420\,408\,733\,265\,254\,900\,228 \\
138 & 1\,368\,258\,799\,027\,090\,054\,156\,898\,176\,278\,204\,683\,768\,324 & 139 & 1\,662\,336\,840\,881\,805\,849\,128\,837\,425\,718\,871\,046\,740\,480 \\
140 & 2\,014\,713\,605\,510\,084\,424\,077\,362\,728\,382\,116\,745\,468\,892 & 141 & 2\,435\,905\,431\,943\,763\,913\,342\,664\,454\,758\,552\,180\,714\,904 \\
142 & 2\,938\,119\,420\,422\,512\,435\,362\,314\,601\,437\,895\,818\,884\,516 & 143 & 3\,535\,487\,276\,176\,554\,572\,808\,759\,573\,379\,576\,996\,058\,628 \\
144 & 4\,244\,325\,007\,242\,198\,498\,223\,595\,606\,929\,550\,688\,844\,356 & 145 & 5\,083\,420\,298\,381\,188\,052\,142\,885\,622\,483\,996\,105\,391\,780 \\
146 & 6\,074\,349\,348\,165\,558\,034\,935\,800\,390\,290\,338\,280\,731\,436 & 147 & 7\,241\,824\,888\,611\,218\,885\,294\,242\,604\,727\,562\,739\,195\,176 \\
148 & 8\,614\,077\,001\,911\,555\,173\,628\,014\,010\,643\,091\,165\,964\,120 & 149 & 10\,223\,268\,202\,275\,746\,869\,212\,947\,450\,409\,575\,166\,133\,608 \\
150 & 12\,105\,944\,058\,054\,650\,516\,551\,159\,051\,040\,874\,653\,901\,172 & 151 & 14\,303\,520\,385\,769\,220\,215\,038\,900\,387\,455\,453\,888\,287\,080 \\
152 & 16\,862\,807\,749\,063\,495\,429\,472\,951\,282\,653\,102\,528\,033\,124 & 153 & 19\,836\,573\,638\,011\,870\,853\,959\,554\,934\,232\,428\,213\,672\,324 \\
154 & 23\,284\,142\,284\,073\,408\,912\,454\,736\,332\,059\,098\,250\,846\,476 & 155 & 27\,272\,031\,580\,321\,874\,391\,215\,913\,521\,433\,396\,220\,785\,924 \\
156 & 31\,874\,626\,023\,111\,210\,883\,864\,441\,233\,391\,725\,409\,464\,580 & 157 & 37\,174\,883\,968\,637\,363\,620\,007\,496\,995\,959\,942\,367\,170\,872 \\
158 & 43\,265\,076\,805\,508\,216\,266\,355\,475\,420\,612\,125\,486\,038\,324 & 159 & 50\,247\,556\,883\,170\,570\,565\,254\,527\,557\,917\,700\,609\,100\,120 \\
160 & 58\,235\,550\,207\,910\,425\,726\,864\,930\,516\,909\,468\,696\,634\,280 & 161 & 67\,353\,969\,026\,635\,532\,169\,370\,485\,168\,872\,827\,204\,843\,052 \\
162 & 77\,740\,238\,468\,847\,945\,354\,755\,558\,865\,288\,136\,843\,819\,212 & 163 & 89\,545\,130\,415\,904\,910\,471\,422\,253\,572\,506\,755\,333\,998\,772 \\
164 & 102\,933\,596\,722\,440\,817\,762\,435\,609\,034\,691\,046\,156\,593\,644 & 165 & 118\,085\,592\,838\,156\,785\,446\,033\,001\,764\,688\,542\,340\,447\,308 \\
166 & 135\,196\,881\,781\,486\,339\,417\,633\,961\,518\,980\,614\,442\,018\,464 & 167 & 154\,479\,807\,314\,274\,175\,790\,812\,124\,205\,195\,840\,949\,909\,624 \\
168 & 176\,164\,024\,074\,848\,093\,981\,288\,558\,343\,956\,129\,206\,775\,340 & 169 & 200\,497\,171\,363\,877\,802\,771\,055\,167\,415\,594\,464\,949\,470\,856 \\
170 & 227\,745\,476\,263\,115\,994\,374\,518\,852\,142\,765\,353\,321\,774\,340 & 171 & 258\,194\,270\,823\,031\,935\,147\,420\,360\,729\,581\,703\,103\,893\,192 \\
172 & 292\,148\,407\,204\,404\,239\,609\,156\,188\,998\,542\,432\,550\,926\,180 & 173 & 329\,932\,553\,925\,213\,529\,877\,916\,639\,377\,288\,959\,157\,700\,824 \\
174 & 371\,891\,355\,772\,583\,515\,619\,476\,195\,632\,221\,660\,557\,401\,704 & 175 & 418\,389\,439\,515\,458\,345\,841\,456\,676\,455\,907\,733\,119\,911\,236 \\
176 & 469\,811\,247\,322\,646\,341\,368\,546\,729\,846\,447\,140\,114\,266\,012 & 177 & 526\,560\,679\,777\,897\,107\,495\,053\,165\,121\,623\,282\,673\,919\,500 \\
178 & 589\,060\,530\,613\,027\,813\,840\,219\,334\,037\,926\,530\,643\,726\,208 & 179 & 657\,751\,695\,774\,588\,250\,012\,066\,795\,040\,916\,990\,585\,805\,692 \\
180 & 733\,092\,140\,220\,004\,886\,277\,778\,144\,947\,008\,465\,322\,894\,128 & 181 & 815\,555\,606\,923\,886\,039\,809\,371\,923\,425\,025\,214\,479\,583\,140 \\
182 & 905\,630\,053\,979\,396\,010\,043\,362\,819\,157\,849\,301\,949\,839\,692 & 183 & 1\,003\,815\,807\,414\,804\,785\,486\,346\,722\,325\,760\,294\,650\,226\,020 \\
184 & 1\,110\,623\,419\,418\,710\,496\,255\,837\,298\,032\,778\,355\,423\,208\,964 & 185 & 1\,226\,571\,224\,081\,424\,369\,390\,873\,888\,300\,683\,556\,165\,996\,044 \\
186 & 1\,352\,182\,585\,511\,707\,527\,474\,462\,981\,901\,671\,710\,399\,062\,940 & 187 & 1\,487\,982\,836\,268\,814\,838\,803\,521\,853\,070\,876\,485\,353\,219\,708 \\
188 & 1\,634\,495\,907\,444\,876\,287\,164\,304\,868\,848\,017\,197\,076\,083\,312 & 189 & 1\,792\,240\,655\,420\,871\,246\,492\,356\,571\,420\,325\,998\,169\,351\,748 \\
190 & 1\,961\,726\,894\,273\,073\,274\,306\,491\,754\,006\,940\,272\,228\,774\,060 & 191 & 2\,143\,451\,146\,991\,436\,834\,149\,114\,293\,059\,838\,885\,386\,886\,644 \\
192 & 2\,337\,892\,133\,045\,902\,483\,910\,961\,240\,053\,564\,622\,437\,488\,844 & 193 & 2\,545\,506\,014\,353\,486\,361\,407\,241\,757\,413\,029\,171\,511\,937\,020 \\
194 & 2\,766\,721\,426\,304\,602\,304\,922\,045\,039\,050\,848\,789\,955\,904\,256 & 195 & 3\,001\,934\,325\,141\,929\,111\,442\,875\,746\,648\,341\,060\,606\,585\,504 \\
196 & 3\,251\,502\,687\,584\,734\,190\,902\,087\,983\,049\,800\,204\,912\,084\,172 & 197 & 3\,515\,741\,103\,086\,941\,506\,041\,619\,262\,403\,762\,777\,414\,651\,540 \\
198 & 3\,794\,915\,303\,435\,882\,276\,925\,609\,709\,386\,769\,687\,878\,168\,036 & 199 & 4\,089\,236\,678\,465\,531\,931\,925\,168\,090\,958\,400\,177\,366\,050\,648 \\
200 & 4\,398\,856\,830\,396\,611\,002\,439\,175\,268\,083\,488\,449\,518\,283\,276 & 201 & 4\,723\,862\,222\,649\,474\,588\,029\,586\,292\,226\,047\,407\,824\,507\,184 \\
202 & 5\,064\,268\,981\,828\,568\,428\,568\,926\,005\,064\,861\,961\,011\,138\,856 & 203 & 5\,420\,017\,913\,876\,162\,135\,989\,912\,544\,683\,993\,554\,055\,807\,740 \\
204 & 5\,790\,969\,797\,068\,705\,967\,693\,372\,797\,690\,564\,519\,894\,697\,528 & 205 & 6\,176\,901\,015\,517\,404\,024\,545\,865\,663\,608\,813\,168\,625\,173\,372 \\
206 & 6\,577\,499\,597\,078\,067\,611\,740\,073\,449\,986\,899\,095\,436\,670\,788 & 207 & 6\,992\,361\,719\,024\,713\,798\,314\,140\,582\,261\,981\,857\,403\,380\,080 \\
208 & 7\,420\,988\,743\,456\,823\,825\,553\,234\,155\,890\,762\,854\,238\,605\,736 & 209 & 7\,862\,784\,842\,162\,426\,402\,174\,783\,189\,435\,246\,495\,337\,931\,320 \\
210 & 8\,317\,055\,267\,530\,705\,804\,651\,715\,647\,937\,412\,405\,771\,017\,216 & 211 & 8\,783\,005\,322\,093\,811\,145\,474\,067\,883\,802\,213\,107\,149\,467\,952 \\
212 & 9\,259\,740\,074\,386\,552\,355\,702\,186\,680\,352\,060\,307\,511\,602\,536 & 213 & 9\,746\,264\,863\,067\,290\,724\,746\,774\,426\,248\,140\,397\,593\,124\,272 \\
214 & 10\,241\,486\,624\,680\,465\,024\,479\,217\,633\,024\,533\,811\,236\,611\,676 & 215 & 10\,744\,216\,073\,112\,137\,272\,109\,738\,346\,312\,956\,112\,203\,437\,428 \\
216 & 11\,253\,170\,750\,760\,221\,296\,055\,512\,602\,641\,811\,260\,378\,306\,740 & 217 & 11\,766\,978\,962\,789\,985\,915\,155\,767\,647\,720\,038\,406\,988\,366\,008 \\
218 & 12\,284\,184\,596\,665\,393\,820\,312\,985\,480\,691\,506\,972\,621\,645\,632 & 219 & 12\,803\,252\,819\,542\,338\,950\,057\,125\,187\,584\,792\,800\,768\,577\,032 \\
220 & 13\,322\,576\,636\,196\,235\,210\,096\,342\,176\,427\,011\,172\,736\,599\,444 & 221 & 13\,840\,484\,280\,058\,425\,183\,348\,893\,359\,321\,324\,812\,310\,361\,724 \\
222 & 14\,355\,247\,399\,785\,928\,104\,264\,763\,265\,996\,107\,002\,357\,205\,704 & 223 & 14\,865\,089\,993\,725\,300\,360\,674\,430\,521\,730\,154\,943\,074\,785\,564 \\
224 & 15\,368\,198\,034\,795\,681\,887\,494\,545\,340\,931\,220\,270\,770\,236\,556 & 225 & 15\,862\,729\,718\,851\,741\,025\,822\,017\,087\,336\,502\,451\,744\,578\,552 \\
226 & 16\,346\,826\,260\,636\,627\,467\,650\,474\,236\,523\,519\,015\,072\,144\,844 & 227 & 16\,818\,623\,153\,137\,358\,713\,385\,949\,286\,949\,939\,527\,691\,282\,828 \\
228 & 17\,276\,261\,798\,643\,804\,607\,851\,261\,414\,249\,702\,325\,764\,181\,840 & 229 & 17\,717\,901\,413\,213\,077\,298\,121\,124\,502\,832\,467\,156\,126\,254\,300 \\
230 & 18\,141\,731\,100\,668\,845\,442\,688\,027\,319\,518\,833\,406\,717\,568\,072 & 231 & 18\,545\,981\,987\,822\,553\,473\,350\,420\,518\,126\,586\,389\,736\,469\,040 \\
232 & 18\,928\,939\,309\,378\,937\,171\,110\,025\,514\,209\,070\,557\,770\,324\,512 & 233 & 19\,288\,954\,329\,053\,509\,395\,700\,638\,069\,633\,931\,886\,987\,054\,020 \\
234 & 19\,624\,455\,982\,838\,952\,058\,306\,078\,795\,569\,960\,888\,244\,982\,036 & 235 & 19\,933\,962\,131\,145\,625\,787\,098\,974\,306\,064\,661\,842\,115\,413\,268 \\
236 & 20\,216\,090\,308\,723\,711\,866\,345\,836\,061\,999\,245\,759\,594\,901\,880 & 237 & 20\,469\,567\,864\,845\,220\,420\,120\,489\,800\,928\,300\,843\,662\,563\,224 \\
238 & 20\,693\,241\,391\,156\,744\,107\,591\,923\,565\,634\,754\,657\,007\,959\,760 & 239 & 20\,886\,085\,340\,861\,151\,197\,075\,178\,723\,508\,876\,709\,517\,316\,404 \\
240 & 21\,047\,209\,750\,380\,854\,077\,691\,648\,928\,332\,261\,522\,782\,991\,872 & 241 & 21\,175\,866\,983\,309\,877\,751\,946\,587\,361\,249\,883\,849\,934\,985\,112 \\
242 & 21\,271\,457\,426\,171\,465\,068\,140\,631\,032\,069\,163\,993\,585\,506\,936 & 243 & 21\,333\,534\,076\,140\,459\,822\,865\,601\,178\,276\,125\,864\,523\,928\,016 \\
244 & 21\,361\,805\,972\,328\,405\,158\,763\,097\,062\,249\,623\,535\,202\,143\,696 & 245 & 21\,356\,140\,434\,314\,630\,201\,190\,229\,273\,139\,873\,665\,775\,589\,320 \\
246 & 21\,316\,564\,084\,178\,621\,380\,644\,330\,507\,271\,331\,958\,530\,876\,556 & 247 & 21\,243\,262\,641\,179\,885\,140\,075\,410\,536\,457\,362\,996\,531\,288\,636 \\
248 & 21\,136\,579\,491\,268\,350\,383\,459\,190\,031\,988\,247\,844\,197\,900\,240 & 249 & 20\,997\,013\,046\,615\,815\,458\,349\,531\,125\,574\,621\,160\,134\,084\,980 \\
250 & 20\,825\,212\,923\,162\,175\,058\,257\,852\,375\,058\,554\,712\,225\,430\,772 & 251 & 20\,621\,974\,976\,597\,630\,875\,235\,569\,810\,667\,083\,443\,148\,194\,996 \\
252 & 20\,388\,235\,249\,088\,330\,243\,578\,363\,844\,981\,270\,745\,529\,830\,124 & 253 & 20\,125\,062\,890\,241\,145\,911\,555\,456\,233\,393\,844\,180\,893\,797\,272 \\
254 & 19\,833\,652\,126\,148\,074\,779\,666\,535\,563\,788\,510\,629\,232\,587\,692 & 255 & 19\,515\,313\,359\,719\,950\,894\,269\,833\,198\,527\,925\,133\,026\,684\,384 \\
256 & 19\,171\,463\,493\,796\,312\,465\,836\,248\,221\,952\,815\,557\,675\,066\,100 & 257 & 18\,803\,615\,575\,604\,066\,197\,871\,208\,087\,451\,531\,888\,390\,717\,660 \\
258 & 18\,413\,367\,866\,951\,467\,380\,366\,754\,325\,883\,874\,145\,052\,333\,108 & 259 & 18\,002\,392\,449\,025\,056\,087\,833\,833\,037\,166\,616\,409\,897\,052\,792 \\
\bottomrule
\end{tabular}
\end{center}
\newpage
\begin{center}
\begin{tabular}{rr@{\hspace{1.2em}}rr}
\toprule
$k$ & $p_k$ & $k$ & $p_k$ \\
\midrule
260 & 17\,572\,423\,473\,765\,220\,293\,250\,007\,011\,294\,536\,039\,375\,454\,024 & 261 & 17\,125\,245\,175\,511\,502\,173\,193\,859\,931\,994\,686\,490\,488\,262\,936 \\
262 & 16\,662\,679\,756\,932\,964\,768\,815\,505\,033\,852\,039\,497\,267\,512\,064 & 263 & 16\,186\,575\,262\,213\,693\,907\,536\,377\,534\,727\,563\,308\,708\,106\,468 \\
264 & 15\,698\,793\,548\,090\,364\,651\,915\,968\,792\,082\,624\,073\,570\,566\,088 & 265 & 15\,201\,198\,459\,697\,978\,054\,164\,624\,850\,289\,880\,309\,779\,202\,736 \\
266 & 14\,695\,644\,313\,348\,927\,337\,544\,879\,535\,491\,701\,025\,601\,007\,512 & 267 & 14\,183\,964\,782\,442\,737\,494\,430\,442\,733\,876\,283\,571\,111\,161\,188 \\
268 & 13\,667\,962\,275\,786\,228\,021\,378\,952\,359\,679\,813\,034\,277\,895\,840 & 269 & 13\,149\,397\,889\,815\,337\,689\,766\,494\,900\,576\,399\,972\,985\,421\,028 \\
270 & 12\,629\,982\,007\,678\,844\,507\,212\,172\,986\,974\,560\,056\,167\,321\,128 & 271 & 12\,111\,365\,609\,006\,372\,228\,289\,870\,355\,902\,547\,079\,570\,658\,216 \\
272 & 11\,595\,132\,344\,578\,909\,816\,582\,151\,410\,283\,804\,144\,110\,917\,100 & 273 & 11\,082\,791\,420\,192\,550\,636\,231\,129\,597\,063\,562\,520\,582\,091\,316 \\
274 & 10\,575\,771\,323\,898\,339\,504\,360\,279\,057\,949\,580\,151\,720\,309\,716 & 275 & 10\,075\,414\,420\,653\,845\,671\,507\,951\,271\,994\,493\,303\,897\,257\,572 \\
276 & 9\,582\,972\,428\,371\,816\,435\,925\,947\,097\,678\,994\,432\,173\,455\,240 & 277 & 9\,099\,602\,779\,528\,047\,309\,021\,948\,229\,557\,113\,320\,748\,871\,860 \\
278 & 8\,626\,365\,863\,016\,200\,676\,449\,928\,978\,725\,185\,041\,244\,913\,132 & 279 & 8\,164\,223\,131\,923\,582\,302\,939\,827\,224\,031\,544\,064\,532\,517\,032 \\
280 & 7\,714\,036\,054\,449\,404\,675\,891\,071\,166\,742\,671\,019\,031\,036\,616 & 281 & 7\,276\,565\,877\,383\,932\,502\,627\,273\,916\,688\,149\,414\,854\,828\,512 \\
282 & 6\,852\,474\,164\,487\,878\,743\,025\,981\,359\,228\,639\,140\,104\,340\,356 & 283 & 6\,442\,324\,065\,817\,295\,864\,098\,343\,169\,379\,836\,305\,674\,097\,580 \\
284 & 6\,046\,582\,268\,576\,469\,189\,850\,355\,322\,079\,571\,766\,606\,416\,676 & 285 & 5\,665\,621\,575\,482\,049\,683\,878\,700\,701\,305\,500\,746\,167\,086\,776 \\
286 & 5\,299\,724\,052\,903\,711\,714\,215\,170\,566\,452\,390\,655\,136\,106\,968 & 287 & 4\,949\,084\,688\,214\,010\,158\,321\,218\,618\,117\,719\,652\,694\,912\,304 \\
288 & 4\,613\,815\,493\,823\,663\,283\,687\,501\,816\,372\,541\,034\,189\,766\,664 & 289 & 4\,293\,949\,994\,276\,649\,934\,637\,413\,632\,100\,522\,789\,045\,702\,616 \\
290 & 3\,989\,448\,032\,499\,349\,342\,573\,309\,339\,589\,333\,675\,274\,768\,812 & 291 & 3\,700\,200\,831\,796\,300\,003\,345\,834\,053\,025\,880\,476\,124\,549\,144 \\
292 & 3\,426\,036\,251\,409\,862\,498\,056\,616\,444\,519\,399\,585\,266\,754\,272 & 293 & 3\,166\,724\,175\,352\,358\,075\,741\,854\,855\,008\,422\,170\,965\,419\,808 \\
294 & 2\,921\,981\,976\,711\,106\,340\,354\,305\,376\,720\,846\,114\,210\,854\,120 & 295 & 2\,691\,480\,002\,648\,384\,413\,838\,965\,163\,530\,538\,083\,262\,120\,764 \\
296 & 2\,474\,847\,028\,795\,484\,321\,265\,030\,479\,267\,086\,208\,246\,737\,232 & 297 & 2\,271\,675\,635\,596\,588\,331\,634\,742\,098\,108\,093\,779\,954\,514\,780 \\
298 & 2\,081\,527\,463\,317\,320\,723\,590\,263\,608\,831\,039\,904\,701\,125\,464 & 299 & 1\,903\,938\,306\,818\,424\,268\,193\,993\,758\,180\,820\,635\,896\,877\,968 \\
300 & 1\,738\,423\,015\,732\,735\,222\,629\,770\,515\,589\,046\,427\,395\,886\,264 & 301 & 1\,584\,480\,170\,302\,077\,274\,029\,945\,932\,214\,430\,092\,751\,276\,584 \\
302 & 1\,441\,596\,507\,762\,298\,278\,886\,159\,160\,516\,862\,780\,259\,964\,076 & 303 & 1\,309\,251\,078\,746\,536\,885\,143\,552\,005\,353\,384\,784\,151\,324\,840 \\
304 & 1\,186\,919\,117\,651\,378\,713\,967\,160\,610\,271\,000\,967\,489\,959\,216 & 305 & 1\,074\,075\,615\,226\,177\,174\,049\,964\,897\,010\,660\,842\,204\,970\,220 \\
306 & 970\,198\,585\,757\,085\,519\,674\,870\,640\,627\,167\,450\,541\,113\,440 & 307 & 874\,772\,025\,085\,424\,768\,798\,157\,853\,644\,457\,152\,946\,400\,468 \\
308 & 787\,288\,559\,292\,707\,502\,779\,510\,530\,094\,463\,746\,439\,571\,960 & 309 & 707\,251\,787\,176\,419\,681\,250\,463\,273\,292\,867\,446\,374\,700\,776 \\
310 & 634\,178\,322\,612\,540\,600\,664\,816\,096\,423\,243\,573\,228\,033\,472 & 311 & 567\,599\,545\,540\,080\,490\,140\,340\,275\,684\,659\,649\,922\,256\,844 \\
312 & 507\,063\,072\,602\,961\,613\,174\,183\,417\,606\,958\,742\,498\,079\,032 & 313 & 452\,133\,960\,444\,292\,521\,320\,190\,423\,305\,259\,815\,984\,576\,460 \\
314 & 402\,395\,656\,271\,560\,678\,544\,849\,898\,794\,223\,346\,226\,486\,832 & 315 & 357\,450\,711\,607\,202\,418\,296\,469\,499\,475\,118\,620\,415\,796\,204 \\
316 & 316\,921\,276\,120\,190\,154\,493\,604\,316\,552\,991\,466\,450\,244\,920 & 317 & 280\,449\,389\,117\,003\,605\,182\,626\,740\,455\,699\,164\,768\,424\,212 \\
318 & 247\,697\,086\,673\,848\,882\,334\,931\,786\,077\,655\,259\,511\,576\,052 & 319 & 218\,346\,342\,537\,823\,999\,887\,642\,611\,381\,320\,619\,953\,985\,144 \\
320 & 192\,098\,860\,836\,241\,304\,388\,925\,935\,585\,037\,890\,253\,680\,564 & 321 & 168\,675\,738\,335\,069\,626\,822\,092\,368\,668\,048\,088\,928\,436\,324 \\
322 & 147\,817\,013\,504\,719\,454\,592\,275\,796\,249\,867\,620\,587\,206\,476 & 323 & 129\,281\,119\,009\,654\,329\,463\,082\,399\,069\,085\,417\,718\,715\,780 \\
324 & 112\,844\,253\,462\,846\,924\,003\,876\,219\,233\,264\,136\,071\,938\,620 & 325 & 98\,299\,687\,401\,577\,953\,627\,155\,575\,575\,728\,350\,879\,664\,360 \\
326 & 85\,457\,017\,471\,220\,906\,415\,444\,700\,834\,063\,436\,919\,218\,728 & 327 & 74\,141\,381\,770\,947\,561\,516\,602\,924\,375\,861\,478\,745\,441\,256 \\
328 & 64\,192\,648\,240\,733\,512\,168\,435\,857\,429\,264\,655\,747\,909\,780 & 329 & 55\,464\,586\,871\,980\,328\,825\,069\,297\,306\,405\,857\,753\,231\,184 \\
330 & 47\,824\,035\,422\,040\,508\,463\,640\,380\,966\,769\,844\,160\,272\,392 & 331 & 41\,150\,067\,221\,578\,914\,202\,427\,648\,903\,865\,770\,884\,978\,296 \\
332 & 35\,333\,168\,596\,735\,680\,511\,362\,895\,075\,441\,429\,216\,935\,136 & 333 & 30\,274\,432\,397\,228\,432\,054\,305\,977\,741\,608\,098\,581\,324\,144 \\
334 & 25\,884\,773\,136\,684\,405\,518\,444\,268\,861\,428\,322\,631\,522\,788 & 335 & 22\,084\,168\,320\,603\,637\,220\,093\,169\,056\,297\,846\,387\,704\,388 \\
336 & 18\,800\,929\,666\,626\,295\,524\,496\,907\,579\,123\,843\,695\,104\,332 & 337 & 15\,971\,007\,115\,747\,273\,536\,811\,302\,496\,517\,556\,242\,285\,596 \\
338 & 13\,537\,327\,794\,784\,355\,993\,912\,653\,359\,588\,246\,524\,140\,768 & 339 & 11\,449\,171\,421\,353\,792\,065\,484\,084\,350\,541\,410\,791\,350\,928 \\
340 & 9\,661\,583\,043\,172\,737\,856\,353\,137\,166\,084\,618\,780\,202\,204 & 341 & 8\,134\,823\,472\,919\,532\,037\,799\,346\,381\,652\,661\,125\,342\,200 \\
342 & 6\,833\,857\,316\,414\,449\,783\,052\,858\,522\,438\,327\,490\,589\,268 & 343 & 5\,727\,878\,093\,007\,083\,507\,503\,155\,350\,347\,220\,178\,410\,720 \\
344 & 4\,789\,869\,609\,587\,006\,244\,204\,162\,519\,874\,278\,625\,778\,880 & 345 & 3\,996\,202\,469\,870\,002\,655\,608\,717\,702\,442\,416\,080\,688\,416 \\
346 & 3\,326\,264\,374\,464\,668\,602\,772\,078\,007\,599\,113\,546\,728\,548 & 347 & 2\,762\,122\,690\,339\,584\,491\,929\,868\,112\,797\,984\,062\,900\,100 \\
348 & 2\,288\,217\,636\,179\,219\,616\,193\,325\,855\,194\,101\,023\,127\,244 & 349 & 1\,891\,084\,338\,168\,115\,398\,565\,518\,701\,422\,408\,342\,484\,692 \\
350 & 1\,559\,101\,954\,435\,232\,788\,594\,358\,419\,846\,568\,599\,188\,696 & 351 & 1\,282\,268\,041\,280\,913\,961\,405\,476\,176\,791\,377\,655\,638\,480 \\
352 & 1\,051\,996\,336\,115\,903\,411\,409\,232\,713\,882\,152\,957\,489\,788 & 353 & 860\,936\,156\,694\,009\,336\,853\,595\,838\,301\,925\,050\,451\,600 \\
354 & 702\,811\,659\,895\,135\,587\,280\,100\,981\,851\,002\,636\,309\,028 & 355 & 572\,279\,262\,469\,105\,988\,425\,087\,227\,203\,025\,310\,207\,344 \\
356 & 464\,801\,597\,535\,336\,553\,300\,614\,807\,645\,989\,286\,014\,472 & 357 & 376\,536\,461\,309\,149\,366\,479\,187\,819\,095\,505\,459\,768\,260 \\
358 & 304\,239\,291\,863\,851\,505\,743\,705\,513\,739\,082\,555\,808\,336 & 359 & 245\,177\,813\,418\,674\,956\,027\,117\,651\,483\,094\,715\,960\,320 \\
360 & 197\,057\,573\,646\,821\,676\,983\,258\,913\,796\,410\,087\,224\,756 & 361 & 157\,957\,196\,093\,749\,886\,722\,528\,644\,767\,868\,200\,520\,788 \\
362 & 126\,272\,263\,524\,183\,680\,159\,413\,271\,879\,313\,824\,695\,188 & 363 & 100\,666\,839\,671\,490\,562\,202\,994\,628\,590\,524\,083\,040\,156 \\
364 & 80\,031\,725\,472\,753\,077\,121\,710\,594\,434\,639\,669\,740\,244 & 365 & 63\,448\,630\,676\,669\,244\,669\,785\,111\,947\,325\,523\,010\,800 \\
366 & 50\,159\,522\,138\,917\,895\,008\,814\,852\,335\,693\,702\,118\,080 & 367 & 39\,540\,485\,768\,412\,330\,090\,582\,625\,947\,666\,783\,907\,784 \\
368 & 31\,079\,509\,702\,087\,668\,202\,027\,067\,422\,914\,957\,156\,788 & 369 & 24\,357\,661\,735\,577\,808\,869\,531\,334\,241\,473\,797\,933\,500 \\
370 & 19\,033\,194\,298\,753\,610\,447\,716\,912\,465\,171\,852\,463\,120 & 371 & 14\,828\,165\,403\,171\,941\,568\,126\,710\,947\,374\,140\,449\,056 \\
372 & 11\,517\,214\,138\,974\,209\,336\,342\,804\,687\,108\,839\,619\,240 & 373 & 8\,918\,174\,653\,826\,834\,030\,560\,998\,516\,399\,765\,073\,072 \\
374 & 6\,884\,253\,340\,895\,838\,105\,372\,702\,626\,354\,622\,824\,480 & 375 & 5\,297\,530\,462\,028\,853\,119\,723\,969\,614\,698\,283\,413\,152 \\
376 & 4\,063\,579\,921\,969\,460\,886\,043\,243\,092\,309\,103\,389\,180 & 377 & 3\,107\,029\,686\,598\,661\,259\,465\,688\,023\,865\,049\,080\,152 \\
378 & 2\,367\,910\,703\,818\,376\,802\,349\,323\,975\,677\,928\,456\,544 & 379 & 1\,798\,664\,438\,421\,306\,927\,227\,681\,448\,732\,649\,494\,444 \\
380 & 1\,361\,698\,563\,562\,889\,542\,443\,292\,693\,043\,828\,728\,344 & 381 & 1\,027\,397\,241\,601\,569\,950\,591\,161\,865\,916\,005\,193\,720 \\
382 & 772\,507\,042\,436\,213\,583\,776\,786\,231\,279\,486\,692\,144 & 383 & 578\,832\,138\,306\,177\,861\,938\,556\,380\,278\,831\,330\,612 \\
384 & 432\,183\,213\,176\,061\,350\,156\,186\,479\,200\,559\,348\,208 & 385 & 321\,533\,746\,999\,783\,169\,809\,772\,250\,869\,336\,730\,180 \\
386 & 238\,345\,176\,668\,028\,233\,813\,670\,047\,401\,285\,179\,168 & 387 & 176\,029\,074\,419\,594\,312\,206\,381\,009\,183\,727\,483\,900 \\
388 & 129\,520\,081\,391\,756\,040\,920\,017\,825\,325\,070\,821\,956 & 389 & 94\,938\,032\,328\,497\,583\,323\,819\,988\,911\,342\,285\,476 \\
390 & 69\,321\,634\,810\,650\,849\,851\,667\,609\,178\,509\,229\,464 & 391 & 50\,419\,335\,356\,987\,005\,433\,764\,617\,430\,742\,256\,420 \\
\bottomrule
\end{tabular}
\end{center}
\newpage
\begin{center}
\begin{tabular}{rr@{\hspace{1.2em}}rr}
\toprule
$k$ & $p_k$ & $k$ & $p_k$ \\
\midrule
392 & 36\,525\,714\,234\,371\,045\,316\,142\,613\,569\,141\,184\,072 & 393 & 26\,353\,987\,072\,352\,316\,589\,910\,061\,034\,695\,397\,528 \\
394 & 18\,937\,029\,242\,544\,309\,375\,296\,442\,075\,163\,750\,104 & 395 & 13\,550\,843\,001\,472\,277\,525\,489\,491\,585\,530\,503\,428 \\
396 & 9\,655\,613\,005\,063\,820\,521\,322\,415\,584\,081\,875\,960 & 397 & 6\,850\,490\,260\,449\,280\,958\,170\,638\,559\,933\,515\,284 \\
398 & 4\,839\,048\,019\,488\,713\,458\,412\,600\,412\,954\,712\,164 & 399 & 3\,402\,999\,430\,016\,417\,439\,817\,201\,586\,971\,757\,384 \\
400 & 2\,382\,284\,418\,298\,168\,314\,634\,456\,987\,459\,930\,352 & 401 & 1\,660\,046\,078\,392\,460\,933\,613\,240\,834\,482\,651\,568 \\
402 & 1\,151\,344\,581\,927\,882\,808\,797\,102\,355\,407\,332\,912 & 403 & 794\,715\,670\,305\,954\,504\,864\,946\,501\,064\,160\,640 \\
404 & 545\,884\,631\,207\,479\,942\,860\,175\,461\,032\,168\,556 & 405 & 373\,106\,334\,844\,504\,365\,368\,116\,167\,804\,222\,228 \\
406 & 253\,726\,412\,393\,626\,848\,680\,040\,646\,137\,349\,228 & 407 & 171\,655\,297\,732\,872\,646\,261\,742\,937\,582\,833\,396 \\
408 & 115\,521\,512\,786\,128\,979\,600\,060\,872\,003\,317\,832 & 409 & 77\,327\,984\,120\,359\,739\,571\,753\,750\,912\,122\,316 \\
410 & 51\,479\,110\,276\,598\,836\,644\,524\,485\,001\,859\,112 & 411 & 34\,079\,756\,802\,588\,989\,819\,589\,099\,927\,987\,368 \\
412 & 22\,432\,712\,043\,203\,062\,462\,703\,322\,431\,490\,312 & 413 & 14\,680\,258\,055\,294\,669\,767\,126\,719\,182\,944\,516 \\
414 & 9\,549\,858\,291\,777\,834\,661\,682\,248\,841\,982\,552 & 415 & 6\,174\,674\,115\,427\,809\,303\,661\,438\,867\,247\,800 \\
416 & 3\,967\,576\,375\,052\,291\,150\,580\,008\,098\,721\,760 & 417 & 2\,533\,194\,533\,591\,826\,329\,001\,108\,144\,688\,200 \\
418 & 1\,606\,863\,883\,901\,963\,561\,095\,551\,245\,417\,900 & 419 & 1\,012\,487\,237\,986\,623\,872\,263\,050\,548\,271\,992 \\
420 & 633\,621\,235\,625\,459\,380\,416\,644\,327\,479\,904 & 421 & 393\,755\,249\,753\,686\,641\,657\,064\,894\,333\,220 \\
422 & 242\,942\,243\,936\,281\,113\,978\,060\,555\,699\,788 & 423 & 148\,792\,133\,516\,646\,420\,031\,725\,207\,893\,916 \\
424 & 90\,442\,752\,608\,301\,371\,547\,503\,071\,738\,464 & 425 & 54\,550\,313\,032\,152\,557\,539\,650\,186\,015\,380 \\
426 & 32\,640\,676\,732\,635\,476\,688\,932\,139\,858\,984 & 427 & 19\,371\,530\,644\,387\,414\,871\,121\,251\,349\,272 \\
428 & 11\,400\,173\,157\,598\,023\,659\,553\,934\,468\,676 & 429 & 6\,651\,148\,321\,205\,234\,682\,412\,199\,456\,892 \\
430 & 3\,845\,999\,347\,026\,672\,279\,034\,808\,092\,168 & 431 & 2\,203\,602\,642\,716\,581\,598\,200\,684\,541\,140 \\
432 & 1\,250\,682\,266\,337\,400\,660\,651\,026\,701\,920 & 433 & 702\,946\,105\,570\,842\,581\,247\,047\,234\,656 \\
434 & 391\,131\,868\,709\,471\,415\,486\,746\,443\,220 & 435 & 215\,381\,258\,229\,571\,911\,203\,330\,463\,104 \\
436 & 117\,334\,457\,854\,350\,880\,552\,570\,499\,796 & 437 & 63\,214\,544\,308\,765\,740\,757\,013\,740\,640 \\
438 & 33\,667\,725\,382\,054\,916\,580\,848\,966\,140 & 439 & 17\,718\,925\,198\,924\,799\,456\,729\,161\,280 \\
440 & 9\,210\,823\,285\,751\,005\,041\,382\,658\,180 & 441 & 4\,727\,111\,591\,987\,042\,086\,069\,452\,080 \\
442 & 2\,393\,953\,032\,956\,992\,994\,044\,758\,052 & 443 & 1\,195\,720\,971\,471\,252\,116\,202\,081\,996 \\
444 & 588\,701\,814\,256\,349\,086\,918\,739\,548 & 445 & 285\,530\,443\,912\,544\,802\,346\,344\,960 \\
446 & 136\,339\,895\,191\,833\,652\,705\,884\,076 & 447 & 64\,048\,493\,300\,097\,387\,021\,823\,076 \\
448 & 29\,579\,456\,410\,281\,574\,190\,087\,936 & 449 & 13\,419\,066\,535\,414\,343\,634\,974\,564 \\
450 & 5\,974\,944\,322\,851\,428\,578\,195\,812 & 451 & 2\,608\,696\,387\,760\,369\,613\,841\,664 \\
452 & 1\,115\,723\,792\,957\,181\,050\,130\,184 & 453 & 466\,940\,425\,005\,976\,324\,684\,700 \\
454 & 190\,995\,992\,501\,886\,351\,047\,636 & 455 & 76\,257\,818\,494\,129\,371\,247\,480 \\
456 & 29\,677\,543\,538\,227\,144\,035\,616 & 457 & 11\,240\,367\,975\,046\,023\,797\,228 \\
458 & 4\,136\,169\,824\,094\,000\,182\,068 & 459 & 1\,475\,903\,056\,926\,443\,086\,472 \\
460 & 509\,615\,379\,437\,483\,532\,564 & 461 & 169\,874\,094\,300\,183\,864\,800 \\
462 & 54\,520\,168\,468\,360\,692\,184 & 463 & 16\,796\,643\,150\,369\,033\,580 \\
464 & 4\,950\,195\,305\,187\,515\,720 & 465 & 1\,390\,008\,869\,759\,617\,204 \\
466 & 370\,137\,757\,851\,111\,640 & 467 & 92\,941\,846\,278\,198\,748 \\
468 & 21\,855\,534\,292\,949\,252 & 469 & 4\,771\,242\,882\,009\,492 \\
470 & 956\,051\,891\,503\,764 & 471 & 173\,130\,881\,340\,948 \\
472 & 27\,709\,776\,532\,512 & 473 & 3\,788\,060\,106\,120 \\
474 & 417\,742\,177\,012 & 475 & 33\,301\,524\,520 \\
476 & 1\,455\,971\,868 & & \\
\bottomrule
\end{tabular}
\end{center}
\end{scriptsize}

\end{document}